\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\iftutex
  \usepackage{lmodern}
  \usepackage{unicode-math}
\else
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage{amssymb}
  \input{glyphtounicode}\pdfgentounicode=1
  \pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\fi
\usepackage{array,booktabs,url}
\usepackage{microtype}% T18
\usepackage[hidelinks,unicode]{hyperref}% T20

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}

\newcommand{\HouseTableSize}{\small}
\makeatletter
\def\@textbottom{\vskip\z@\@plus.5\linespacing}

\def\section{\@startsection{section}{1}%
  \z@{1.5\linespacing\@plus.5\linespacing}{.75\linespacing}%
  {\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{\linespacing\@plus.5\linespacing}{-.5em}%
  {\normalfont\bfseries}}
\def\thm@space@setup{%
  \thm@preskip=.7\baselineskip\@plus.2\baselineskip\@minus.2\baselineskip
  \thm@postskip=\thm@preskip}

\newcommand{\proofstep}[1]{\par
  \addvspace{.5\linespacing\@plus.7\linespacing}%
  \noindent{\normalfont\bfseries #1.}\hskip5\p@\@plus\p@\@minus\p@
  \ignorespaces}

\AtBeginDocument{\let\house@label\label \def\label#1#{\house@labeli{#1}}}
\def\house@labeli#1#2{\house@label#1{#2}\ifvmode\nobreak\fi}

\let\house@makecol\@makecol
\def\@makecol{\ifvoid\footins\else
  \dimen@\dp\@cclv \setbox\@cclv\vbox{\unvbox\@cclv\kern-\dimen@}\fi
  \house@makecol}

\let\house@mmeasure\mmeasure@
\def\mmeasure@#1{\house@mmeasure{#1}\global\dt@ptrue}

\AtBeginDocument{\let\glb@currsize\relax}

\def\@cite#1#2{{\@citestyle[\citeform{#1}\if@tempswa,~#2\fi]}}

\def\@settitle{\begin{center}\baselineskip14\p@\relax
  \bfseries\@title\end{center}}
\let\house@maketitle\maketitle
\def\maketitle{\edef\shorttitle{\expandafter\expandafter\expandafter
  \unexpanded\expandafter\expandafter\expandafter{\shorttitle}}%
  \house@maketitle}
\makeatother

\allowdisplaybreaks

\newcommand{\PaperTitle}{A census of cyclic ternary Legendre pairs\texorpdfstring{\\}{ }through length 50 and at length 56}
\newcommand{\ShortPaperTitle}{Cyclic ternary Legendre pairs}

\newcommand{\PaperAuthor}{Benedek Blackthorn}
\newcommand{\PaperEmpty}{}
\newcommand{\PaperDOI}{10.5281/zenodo.25437271}
\newcommand{\PaperORCID}{0009-0004-3906-2919}
\newcommand{\ReleaseVersion}{1.1.0}
\newcommand{\PaperAuthorNote}{Independent researcher.
  ORCID \href{https://orcid.org/\PaperORCID}{\PaperORCID}.
  Version \ReleaseVersion.
  \ifx\PaperDOI\PaperEmpty\else DOI \href{https://doi.org/\PaperDOI}{\PaperDOI}.\fi}
\newcommand{\PaperDate}{20 December 2026}
\newcommand{\PaperKeywords}{Legendre pairs, ternary sequences, periodic autocorrelation, cyclotomic norms}

\ifPDFTeX\pdfglyphtounicode{Eth}{0110}\fi
\newcommand{\one}{\mathbf{1}}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfsubject={Version \ReleaseVersion},pdfkeywords={\PaperKeywords},pdflang={en}}
\title[\ShortPaperTitle]{\PaperTitle}
\author{\PaperAuthor}
\thanks{\PaperAuthorNote}
\ifx\PaperDate\PaperEmpty\date{}\else\date{\PaperDate}\fi
\begin{document}

\begin{abstract}
Kotsireas, Liu and Winterhof conjectured that cyclic ternary Legendre pairs exist at every length congruent to two modulo three. The first exception is 47. An exhaustive census gives 155 equivalence classes at the fifteen admissible lengths through 44 and none at 47 or 50. A separate exhaustive search excludes 56. Existence at 53 remains open. At 47, the first search produced 794 hash collisions between rows in compatible orientations; all fail direct lag checks, and separately one finite-field character rejects all 46 relative orientations of each pair. At 50 a ternary word has a ternary mate precisely when it has an Eisenstein-integer complement satisfying the full group-ring equation (including the zero lag); the empty census therefore excludes these integral complements as well. In the quotient problem, a signed companion is a second histogram with the prescribed totals and folded correlations, allowing negative counts. Among prime widths above three, exactly five and seven admit a signed companion whenever the integral norm equation has a solution, with sharp nonnegativity thresholds at heights 22 and 32.
\end{abstract}

\maketitle

\section{The first gap in the ternary census}\label{sec:intro}

Let $C_n=\Z/n\Z$, $n\ge2$, let $\omega=\exp(2\pi i/3)$, and write $E=\Z[\omega]$. A word $A$ is a function from $C_n$ to $\{1,\omega,\omega^2\}$. At lag $s$, compare each letter with the one $s$ positions later:
\[
 P_A(s)=\sum_{j\in C_n}A(j)\overline{A(j+s)}.
\]
Two words $A,B$ form a \emph{cyclic ternary Legendre pair} if \mbox{$P_A(s)+P_B(s)=-2$} for every $s\ne0$. At zero lag each autocorrelation equals $n$. Neither word need have constant, or even real, autocorrelation. A length $n$ is \emph{admissible} if $n\equiv-1\pmod3$. Kotsireas, Liu and Winterhof gave examples at every such length through 32 and conjectured existence at every admissible length \mbox{\cite[\S4 and Conjecture~10 in \S4.4]{KLW}}.

\begin{theorem}[Length $47$, computer-assisted]\label{thm:47}
There is no cyclic ternary Legendre pair of length $47$.
\end{theorem}

Table~\ref{tab:census} classifies the pairs at every admissible length through 50. We identify pairs under the following operations.
\begin{itemize}
\item on either row independently, a cyclic shift, multiplication by a cube root, or the adjoint $A(j)\mapsto\overline{A(-j)}$;
\item on both rows together, $j\mapsto uj$ for one unit $u\in(\Z/n\Z)^\times$, or complex conjugation;
\item exchange of the two rows.
\end{itemize}
The adjoint preserves each directed autocorrelation. A common time unit permutes the lags. Taking both adjoints and the common unit $-1$ already gives simultaneous conjugation.

The table gives both the number of classes and the number of ordered pairs with both row sums fixed at $-1$. Every class has such a representative by Lemma~\ref{lem:normal}.

\begin{theorem}[Census, computer-assisted]\label{thm:census}
At the seventeen admissible lengths $2\le n\le 50$, the numbers of equivalence classes and of ordered pairs with both row sums $-1$ are given in Table~\ref{tab:census}. There are 155 classes altogether, and the length-50 row is empty.
\end{theorem}

\begin{table}[tbp]
\caption{Complete census at the admissible lengths through 50. Each ordered count fixes both row sums at $-1$. Allowing both row phases multiplies these counts by nine.}
\label{tab:census}\centering\HouseTableSize
\begin{tabular}{rrr@{\quad}rrr@{\quad}rrr}
\toprule
$n$&Classes&Ordered&$n$&Classes&Ordered&$n$&Classes&Ordered\\
\midrule
2 & 1 & 4 & 20 & 14 & 300,800 & 38 & 5 & 1,039,680 \\
5 & 1 & 100 & 23 & 3 & 279,312 & 41 & 3 & 201,720 \\
8 & 2 & 384 & 26 & 32 & 962,624 & 44 & 59 & 9,137,920 \\
11 & 2 & 14,520 & 29 & 5 & 565,152 & 47 & 0 & 0 \\
14 & 2 & 14,112 & 32 & 8 & 1,048,576 & 50 & 0 & 0 \\
17 & 4 & 83,232 & 35 & 14 & 1,940,400 &  &  &  \\
\bottomrule
\end{tabular}
\end{table}

Every admissible length below 47 has a class in Table~\ref{tab:census}. Together with Theorem~\ref{thm:47}, this makes 47 the first counterexample to the conjecture. Length 53 is the first unresolved admissible length. Theorem~\ref{thm:56} gives the separate exclusion at length 56.

Section~\ref{sec:47} explains which pairs the search must generate at 47 and how it tests the survivors. One character suffices to reject all relative orientations of the listed candidates. A stronger norm argument rules out \emph{any} mate for either word in each comparison. The exhaustive generation supplies the link between these tests and Theorem~\ref{thm:47}.

At composite lengths we first count letters in residue classes, then recover the possible orders within each class (Sections~\ref{sec:census} and~\ref{sec:56}). At length 50, Theorem~\ref{thm:factor-reconstruction} shows why allowing an integral row cannot restore a missing mate. Section~\ref{sec:signed} studies the quotient equations themselves. It determines when the integral norm equation suffices to complete a histogram and when its prescribed colour totals impose a further obstruction.

\subsection*{Earlier examples}
Moreno-Mej\'ia and Jim\'enez-Hern\'andez~\cite{MMJH} deposited restricted searches at lengths 35, 41 and 44. We checked each of their $104{,}020$ records at every lag. Their 120 records at 35 all represent one of the 14 census classes. Their 60 records at 41 represent all three classes, twenty times each. At 44 their $103{,}840$ records represent all 59 classes, $1{,}760$ times each. The unrestricted census shows that those lists contain a representative of every class at 41 and 44. Their Lean deposit~\cite{MMJHLean} checks one witness at each of these three lengths. Their searches at 47 and 50 impose restrictions and give no unrestricted count. They hashed autocorrelation profiles and checked matches exactly~\cite[README]{MMJH}.

At length 35, Wu~\cite[Theorem~1 and Table~1]{Wu} gives a witness and counts $2{,}400$ ordered normalized pairs with both words fixed by multiplication by $6$ modulo 35. These pairs belong to the class in the Moreno-Mej\'ia--Jim\'enez-Hern\'andez list. The witnesses of \mbox{Laughing Bear}~\cite[\S2]{Bear} and Cannon~\cite[Theorem and its proof]{Cannon} give two other classes. Hamor's census report~\cite[\S\S3--4]{Hamor} gives complete lists at 14, 20 and 38. Under the action above, all three lists give the same least representatives as the supplement. At length 26 the $m$-sequence construction recalled in~\cite[\S2.3]{KLW} gives one of the 32 classes.

\section{Normalization, lags and orbit counts}\label{sec:count}
Write $A(j)=\omega^{a_j}$. Let $D_{A,r}(s)$ count the indices $j$ at which $a_j-a_{j+s}=r\pmod3$. A pooled lag with difference counts $(x,y,z)$ has value $(x-z)+(y-z)\omega$. Since $x+y+z=2n$, the target $-2$ says exactly that
\begin{equation}\label{eq:counts}
 n=3h-1,\qquad (x,y,z)=(2h-2,2h,2h).
\end{equation}
This explains the length condition and replaces complex equalities by integer counts. The normalization and contents below specialize \cite[Theorems~1 and~4]{KLW}.

\begin{lemma}\label{lem:normal}
Each row of a ternary Legendre pair has a unique phase for which its sum is $-1$. Its multiplicities of $1,\omega,\omega^2$ are then $(h-1,h,h)$.
\end{lemma}
\begin{proof}
Summing the pooled autocorrelations over all lags gives $|\sum A|^2+|\sum B|^2=2$. Each row sum is congruent to $n\equiv-1$ modulo $1-\omega$, so neither vanishes. Their squared norms are positive integers and therefore both equal one. The six Eisenstein units are $\pm1,\pm\omega,\pm\omega^2$; reduction modulo $1-\omega$ selects the three negative ones. This gives the unique phase. Now compare coefficients in $a+b\omega+c\omega^2=-1$ and use $a+b+c=3h-1$.
\end{proof}

Read $01110222$ and $01210212$ as exponents of $\omega$. At lags $1,2,3,4$ their correlations are $(2,-1,-4,-1)$ and $(-4,-1,2,-1)$. They sum to $-2$ at each lag: the $2$ in the first row offsets the $-4$ in the second at lag one; at lag three their roles reverse. The remaining lags follow from $P_A(-s)=\overline{P_A(s)}$. A time unit applied to one row alone can break the pair equation. For instance, $u=3$ on the first row gives $P_A(3)+P_B(1)=-8$.

After normalization, take each unit $u$ in turn. On each row take the least exponent word among $a_{uj+t}$ and $-a_{-uj+t}\pmod3$ over every shift $t$. Sort the two least words; keep the least sorted pair over $u$. All comparisons are lexicographic. These are precisely the choices in the stated action: shifts and adjoints can be moved past a unit by changing the shift, and exchange can be done last. The resulting words, called a \emph{pair frame}, agree for two pairs if and only if the pairs are equivalent. The orbit size counts distinct ordered normalized pairs under these operations. There are $n$ shifts, three phases and two choices of adjoint on each row. Together with the $\varphi(n)$ common units and the choice of row order, these give $8(3n)^2\varphi(n)$ actions counted with multiplicity. By Lemma~\ref{lem:normal}, exactly one of the nine phase choices gives both row sums $-1$. Each orbit in the unrestricted alphabet therefore has nine times its normalized size. For example, the 14 classes at length 35 account for $1{,}940{,}400$ ordered normalized pairs or $17{,}463{,}600$ ordered pairs with both phases free.

\section{The length-47 exclusion}\label{sec:47}
At an admissible prime length $p=3h-1\ge5$, start with the set of positions of the deficient symbol $1$. Translate it to make the sum of its positions zero in $C_p$. Its size $h-1$ is nonzero modulo $p$, so exactly one translation works. Take a representative under the remaining units and fill all other sites with the two colours of multiplicity $h$. For a filled row it suffices to keep the directed vector $(D_{A,1}(s))_{s\ne0}$: the opposite lag gives $D_{A,2}(s)$, and the length determines $D_{A,0}(s)$. For every relative unit, look up the coordinatewise complement of this vector to $2h$ in the table of \emph{all} support shapes. Keep repeated vectors and allow a row to match itself. Fixing the colour at the first available site chooses between a row and its conjugate. Conjugation reverses the directed lag profile, and the adjoint of either row is allowed. Thus conjugation of just that row can be accounted for in the join by also testing the opposite relative unit. For example, at length 11 the two words $\mathtt{00012122112}$ and $\mathtt{00210122121}$ form a pair even though their deficient supports are affinely inequivalent. Their lag-one values are $-1-3\omega$ and $-1+3\omega$; conjugating the second alone destroys the cancellation. The translations, units and colour choices above give a representative of every pair. Equation~\eqref{eq:counts} makes full-vector complementarity equivalent to the native lag equations.

\begin{proof}[Proof of Theorem~\ref{thm:47}]
\proofstep{Count the deficient supports} At 47 the row multiplicities are $(15,16,16)$. There are $\binom{47}{15}/47$ centred deficient supports. Among the 45 nonidentity units only $-1$ can fix a 15-set: the other units have order 23 or 46. A fixed set for $-1$ consists of 0 and seven opposite pairs.
Burnside's formula gives
\[
 \frac{1}{46}\left(\frac{\binom{47}{15}}{47}+\binom{23}{7}\right)=347{,}653{,}944
\]
affine support classes.

Summing the pooled correlations against a nonprincipal character gives
\[
 |\widehat A(\chi)|^2+|\widehat B(\chi)|^2=2\cdot47+2=96.
\]
Thus each row power is at most 96.

Let $Z$ and $Y$ be the indicators of the positions of $1$ and $\omega$. At a nonprincipal character the row transform is $(1-\omega^2)\widehat Z+(\omega-\omega^2)\widehat Y$. The bounds at a frequency and its negative constrain $\widehat Y$ to two disks of radius $\sqrt{32}$, since $|\omega-\omega^2|^2=3$ and each row power is at most 96. Disjoint outward-rounded disks rule out the support. A separate CPU program regenerated all $347{,}653{,}944$ support classes. For all 512 shards, the hashes of the regenerated support lists and eligibility decisions matched those of the generation inputs. In each of the $110{,}691{,}633$ discarded cases it suffices to exhibit a character for which $3|\widehat Z|^2>128$: the distance between the two disk centres is $\sqrt{3}|\widehat Z|$, and each disk has radius $\sqrt{32}$. Certified rational enclosures for the roots of unity verified this strict inequality for every discarded support. The remaining $236{,}962{,}311$ supports supply the input to the filling stage.

\proofstep{Generate the fillings} For each surviving support, fix the first free site to $\omega^2$. The relative-unit join restores the exchange of the two nondeficient colours as above. Split the 31 free sites into sets of size 15 and 16 and try complementary numbers of $\omega$ letters. With coordinates scaled by $10^6$, the generator enlarges each disk radius to $\lceil 10^6\sqrt{32}\rceil+62$. Each rounded coordinate has error bounded by one unit. Subtracting a centre with 15 terms from a filling with 16 terms gives coordinate error at most 31. The Euclidean error is bounded by the sum of the two coordinate errors, at most 62. Write \(c,d\) for the integer disk centres and \(R\) for the enlarged radius. For \(c\ne d\), divide \(c-d\) by \(\lceil\|c-d\|\rceil\) and truncate each coordinate toward zero to a multiple of \(2^{-28}\). The resulting vector \(v\) and its perpendicular both have norm at most one. Take \(v=(1,0)\) when \(c=d\). A point \(X\) in both disks projects along \(v\) to within \(R\) of both projected centres. With \(M=(c+d)/2\), averaging the two squared distances also gives
\[
 \|X-M\|^2\le R^2-\tfrac14\|c-d\|^2 .
\]
Its perpendicular projection therefore lies within the upward-rounded square root of this bound from the projection of \(M\). Truncating the projections of the two partial sums and of a centre or midpoint costs less than three units in total. Each window includes three units of padding. A partial sum on the 15-site side has norm at most \(15(10^6+\sqrt{2})<16\cdot10^6\), so its projection also lies within the tabulated bins. The generator uses these windows at twelve frequencies, then checks both squared distances at all 23 opposite-frequency representatives.

Two direct CPU controls, each on three supports, enumerated all $1{,}803{,}241{,}170$ assignments on those six supports and reproduced the sets of rows passing the disk tests. A second check reproduced complete cells, the files from which both joins read. Direct CPU enumeration recovered all $61{,}357$ rows in the ten cells with at most 26 supports. For a test at full cell size, split the centred supports according to whether they contain site zero. We selected one cell from each part by hashing its input address. Each contains $3{,}072$ supports. Directly testing their $1{,}846{,}518{,}958{,}080$ fillings gave $2{,}948{,}692$ bank rows. With the original encoder, all twelve files matched the recorded byte lengths and SHA-256 digests. These twelve cells contain 6,274 of the eligible supports. The other 77,378 cells are documented by their recorded inputs and output digests.

\proofstep{Test every relative alignment} On the filled rows, discard a row if at any nonzero lag $D_{A,1}(s)>32$ or $D_{A,0}(s)>30$. The first test covers residue two by reversal of the lag. These bounds follow because a mate must supply the remaining nonnegative counts in $(30,32,32)$. The disk tests kept $111{,}437{,}696{,}977$ rows. The count test removed none. Ordering the 46 lags by powers of a primitive unit turns relative units into cyclic shifts. The least rotations of a row's directed-count vector and its complement to 32 determine the same unordered key for any true mate. The join keeps opposite orientations and ties, including a row paired with itself. A hash collision can only add candidates. Two programs joined the same bank in all $1{,}024$ buckets using its stored 62-bit tags. Each found the same 794 tag collisions in compatible orientations. None had complementary full profiles under any relative unit. The full bank occupied 1.79~TB. The supplement retains the bucket records and both literal words for every collision. For each of the 794 pairs it tests all 46 relative units and all 46 nonzero directed lags, giving $36{,}524$ orientations and $1{,}680{,}104$ lag checks.
A mate would occur in one of the checked orientations and satisfy every nonzero lag. Each checked orientation fails at least one nonzero lag.
\end{proof}

A separately written search used the same deficient supports and Fourier bound, with a different choice of support representative and a two-pass join. It matched both support counts in all 512 subdivisions and kept $111{,}437{,}697{,}906$ rows, a net increase of 929 over the first search. The first search minimizes the support mask in site order, the second in the order of powers of five modulo 47. Moving the support can exchange which colour is fixed at the first free site. The exact Fourier powers are permuted, but a rounded disk decision can change. The supplement exhibits fourteen words from shard 195 of the stream whose supports contain zero for which the two colour choices differ. All fourteen exceed the exact power cap of 96. The join retrieved $688{,}606$ rows from $344{,}298$ shared 53-bit fingerprints. None had complementary directed-count profiles. The proof of Theorem~\ref{thm:47} uses only the first search; the source, work-unit plan and execution records of the second are in the computation archive (Section~\ref{sec:evidence}).

\subsection*{Why the terminal words fail}

One finite-field calculation disposes of every relative clock of every
listed pairing. Each of the norm tests below can rule out every mate of an individual word.

\begin{proposition}[One character for all terminal pairings]\label{prop:terminal-character}
Put \(p=111\,109\), \(\eta=68\,127\) and \(t=102\,946\) in
\(\mathbb F_p\). For an exponent word \(w\), put
\[
  P(w)=
  \left(\sum_{j=0}^{46}\eta^{w(j)}t^j\right)
  \left(\sum_{j=0}^{46}\eta^{-w(j)}t^{-j}\right).
\]
For each of the 794 listed pairs \((a,b)\) and every nonzero \(u\bmod47\),
let \(b_u(j)=b(uj)\). Then \(P(a)+P(b_u)\ne96\) in \(\mathbb F_p\).
\end{proposition}
\begin{proof}
The elements \(\eta\) and \(t\) have orders 3 and 47, respectively.
In a native pair the product of the two sums is the Fourier evaluation
of the periodic autocorrelation. Adding the two rows gives 94 at lag
zero and \(-2\) at each other lag. Since \(\sum_jt^j=0\), the pooled
value must be \(94+2=96\).

For the finite check, work in
\(\mathbb F_p[X]/(X^2+X+1)\) with conjugation \(X\mapsto X^2\).
Under the two substitutions \(X=\eta,\eta^{-1}\), the element
\(93\,471+30\,490X\) goes to \(t,t^{-1}\). Thus the two sums defining
\(P\) are the two components of one evaluation, and \(P\) is its norm.
Lean checks the 141 weights for the three letters at the 47 sites,
sums them for each word and checks all \(794\cdot46=36\,524\)
inequalities. The supplement also evaluates the two sums directly in
the prime field. The exhaustive search supplies the list to which the
proposition applies.
\end{proof}

Let $\xi$ be a primitive 47th root of unity. Write
$A(X)=\sum_{j=0}^{46}A(j)X^j$. At every primitive frequency, the squared
moduli of a pair add to $96$. This identity follows by multiplying out the
two squares and summing the lag equations. The same multiplication is
valid in a finite ring with conjugation.

\begin{lemma}[An inert prime excludes a mate]\label{lem:inert-mate}
Let $A$ be a ternary word of length 47, let $p\equiv2\pmod3$ be prime, and put $R=(\Z/p^2\Z)[\omega]$. Suppose
$z^{47}=1$, $z\bar z=1$ and $\sum_{j=0}^{46}z^j=0$ in $R$.
If $96-A(z)\overline{A(z)}$ is divisible by $p$ and nonzero in
$\Z/p^2\Z$, then $A$ has no ternary mate.
\end{lemma}
\begin{proof}
A mate $B$ would give this residual as the norm of $B(z)$.
The norm in $R$ is $x^2-xy+y^2$. Modulo $p$ it can vanish only when
$x=y=0$: otherwise $-x/y$ would be a nontrivial cube root in
$\mathbb F_p$ (the case $y=0$ is immediate). Both coordinates would
therefore be multiples of $p$, giving norm zero modulo $p^2$.
\end{proof}

For example, take the exponent word
\[
  \mathtt{00021221011102022010222011001201021002111222121}.
\]
At $p=281$ and $z=10\,300+1\,104\omega$ the residual is
$51\,704=184\cdot281$ modulo $281^2$. This single congruence rules out
every mate for the word.

A second test uses the square frequencies together. Put $e=1+2\omega$
and $g=\sum_{u=1}^{46}(\frac{u}{47})\xi^u$, where the symbol is the
quadratic character. The quadratic Gauss sum gives $e^2=-3$ and
$g^2=-47$. One can also check the latter identity by multiplying the
47 coefficients and using $1+\xi+\cdots+\xi^{46}=0$. Write $H$ for
the 23 nonzero squares modulo 47 and form
\[
 D=\prod_{u\in H}\frac{96-A(\xi^u)\overline{A(\xi^u)}}{3}
   =\frac{a+b e g}{2}, \qquad N=\frac{a^2-141b^2}{4}.
\]
Each \(A(j)-1\) is divisible by \(1-\omega\), and \(\sum_j\xi^{uj}=0\). Thus \(A(\xi^u)/(1-\omega)\) is integral. Each factor in \(D\) is 32 minus the norm of this quotient and is integral as well. The square time units and complex conjugation fix \(D\), so it lies in \(\mathbb Q(eg)=\mathbb Q(\sqrt{141})\). Since 141 is squarefree and \(141\equiv1\pmod4\), its ring of integers gives the displayed form with \(a,b\in\mathbb Z\) of equal parity.

Suppose a mate $B$ exists. Normalize its row sum to $-1$
by Lemma~\ref{lem:normal}. Then
\[
 \gamma=\prod_{u\in H}\frac{B(\xi^u)}{1-\omega}
 \quad\hbox{satisfies}\quad
 \gamma\bar\gamma=D,\qquad (1-\omega)^{23}\gamma\equiv-1
 \pmod{1-\xi}.
\]
Indeed $(B(j)-1)/(1-\omega)$ takes the three integral values
$0,-1,\omega^2$, and $\sum_j\xi^{uj}=0$. The congruence follows by
putting $\xi=1$, since $\Phi_{47}(1)=47$. To see where $\gamma$ lies, write its 47 coefficients
in $E$, subtracting the coefficient at zero from every coefficient.
This representative is unique. Its coefficients are constant on $H$
and on the nonsquares. Their two period sums are $(-1+g)/2$ and
$(-1-g)/2$. Hence $\gamma\in E[(g-1)/2]$.

Let $\sigma$ change the sign of $g$ alone and $\tau$ the sign of $e$
alone. The two elements
\[
 t=\gamma\sigma(\gamma)=\frac{x+ye}{2},\qquad
 v=\gamma\tau(\gamma)=\frac{h+kg}{2}
\]
are algebraic integers of norm $N$ in the two quadratic fields. Thus $x^2+\nobreak3y^2=\nobreak h^2+\nobreak47k^2=\nobreak 4N$, with equal parities in
each pair. The residue condition also gives
$(1-\omega)^{46}t\equiv1\pmod{47}$ in $E$. A missing quadratic
representation or an incompatible residue excludes $B$.

The two representations must come from the \emph{same} $\gamma$.
Write $4\gamma=l_0+l_1e+l_2g+l_3eg$ with integral $l_i$.
Since $tv=\gamma^2\sigma(D)$, the trace of $\gamma^2$ is
$T=(axh+141byk)/(2N)$ for $N\ne0$. Squaring the four signed sums
of the conjugates of $\gamma$ gives
\[
\begin{aligned}
 l_0^2&=T+2(x+h+a), & -3l_1^2&=T+2(x-h-a),\\
 -47l_2^2&=T+2(-x+h-a), & 141l_3^2&=T+2(-x-h+a).
\end{aligned}
\]
Each right side determines at most two choices for its coefficient.
Membership in \(E[(g-1)/2]\) requires \(l_1+l_3\) and \(l_2+l_3\) even and \(l_0+l_1+l_2+l_3\equiv0\pmod4\), by expanding in the basis \(1,\omega,(g-1)/2,\omega(g-1)/2\). The final tests check the three conjugate products and the residue at \(g=0\) in \(E/47E\simeq\mathbb F_{47^2}\). Every tabulated norm \(N\) is positive and coprime to \(2\cdot3\cdot47\).

The two quadratic fields discard most of the time coordinates. To keep
them, work in the group ring \(E[X]/(X^n-1)\), with
\(E=\mathbb Z[\omega]\). Write \(J=1+X+\cdots+X^{n-1}\).
Let \(\rho\) reverse time (\(X\mapsto X^{-1}\)) and let \(\tau\)
conjugate the coefficients while fixing \(X\). The adjoint is
\(F^*=\rho\tau F\). For a word \(W\) with sum \(-1\), put
\(U_W=(W-J)/(1-\omega)\). Its coefficients are \(0,-1,\omega^2\).

\begin{lemma}[An integer time norm]\label{lem:scalar-time}
Let \(n=3m-1\), and let \(B\) be a ternary word of length \(n\) with
sum \(-1\). Put \(Y=U_B\tau(U_B)-mJ\) and \(H=U_BU_B^*-2mJ\).
Then \(Y\) has integer coefficients, \(Y(1)=m\), and
\[
                 Y\rho(Y)=H\rho(H)-3m^2(m-1)J .
\]
If \(A,B\) form a normalized pair, then \(H=2m-U_AU_A^*\).
\end{lemma}
\begin{proof}
Conjugating \(U_B\tau(U_B)\) fixes it coefficient by coefficient.
The fixed elements of \(E\) are the rational integers. Each normalized
word has \(U_W(1)=-2m-m\omega\), of norm \(3m^2\). Thus
\(Y(1)=3m^2-mn=m\).

Multiplication by \(J\) gives \(JF=F(1)J\). For \(V=U_B\tau(U_B)\)
and \(F=U_BU_B^*\), the four factors of \(V\rho(V)\) are exactly
those of \(F\rho(F)\). Subtract the constant rows in \(Y=V-mJ\)
and \(H=F-2mJ\), using \(F(1)=V(1)=3m^2\) and \(J^2=nJ\).
The difference \(Y\rho(Y)-H\rho(H)\) is \(-3m^2(m-1)J\).

Finally \(W=J+(1-\omega)U_W\) gives \(WW^*=3U_WU_W^*-(n+2)J\).
If \(A,B\) form a pair, their pooled autocorrelation is
\(AA^*+BB^*=2(n+1)-2J\). Substitution gives \(F-2mJ=2m-U_AU_A^*\).
\end{proof}

At length 47 take \(m=16\) and \(H=32-U_AU_A^*\).
In particular the squared length \(S=\sum_j Y_j^2\) is prescribed by
\(A\): it is the coefficient at zero of \(H\rho(H)-11\,520J\).
Suppose \(p\equiv1\bmod141\) is prime and \(H\) vanishes after substituting
\(\omega=\eta,\ X=r\), of orders 3 and 47 in \(\mathbb F_p\).
Since \(J(r)=0\), the lemma gives \(Y(r)Y(r^{-1})=0\).
Thus at least one of two linear congruences on the integer row \(Y\)
holds at each such prime.

\begin{proposition}[The terminal catalogue]\label{prop:terminal-norms}
None of the \(1\,588\) individual words in the 794 terminal pairings
has a ternary mate.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:inert-mate} excludes $1\,125$ distinct words. The Eisenstein
representation and its residue exclude another 212, and the simultaneous
quadratic test excludes 217 more. These three tests reach 728, 776 and
794 pairings cumulatively. The quadratic calculation lists the
representations by dividing \(x^2+dy^2=4N\) by \(g^2\), where \(g=\gcd(x,y)\). For each resulting \(m=4N/g^2\), it proceeds by
enumerating every root of \(r^2=-d\bmod m\), and finding the vectors
of squared length \(m\) with \(x=ry\bmod m\). The complete factorizations
and the coefficient bounds are in the supplement.

For each of the remaining 34 words take \(S\) and the splitting primes
in the supplement. Here \(202\le S\le298\). Translate \(Y\) so that
\(\sum_j jY_j=0\bmod47\): translation by one adds \(Y(1)=16\) to this
moment. Translation preserves every root condition. Reversal exchanges
the choices \(r,r^{-1}\) at all primes at once, so one can fix the
choice at the first prime. The 34 words give 181 sign choices in total.

Each choice defines an affine lattice in \(\sum_j y_j=16\).
Eliminating \(y_{46}\) leaves 46 coordinates. The coefficient of
\(y_0\) in the moment equation is \(-46\bmod47\); in the root
condition it is \(1-r^{46}\bmod p\). These are units. The Chinese
remainder theorem gives the homogeneous index \(M=47\prod p\) in
\(\mathbb Z^{46}\). The verification program checks each supplied origin and basis
against the congruences and verifies the Gram determinant \(47M^2\).
Indeed the last coordinate of a homogeneous row is minus the sum of
the others, so the 47 maximal minors have the same absolute value.
Cauchy--Binet then certifies the full index.

Exact integer sphere enumeration finds no vector with squared length
at most \(S\) in any of these 181 cosets. At each coordinate the reader
uses the integer square root of the remaining squared-radius bound
and includes both endpoints. A control made from a single known word
recovers its integer row at exactly the boundary \(S=270\).
This proves the assertion for every listed word. Coverage of the list
in Theorem~\ref{thm:47} comes from the exhaustive search.
\end{proof}

The arithmetic obstructions distinguish ternary mates from complex
complements. Of the 1\,588 length-47 words, exactly 1\,583 have a complementary row over
\(\mathbb C\). The other five already exceed Fourier power 96.
To check the split, enclose each \(141\)st root of unity by a square
whose coordinates have error at most \(10^{-10}\). Summing 47 terms
bounds each component of \(A(z)\) with error \(47\cdot10^{-10}\).
These rational intervals decide the strict inequality at every maximum.
The trivial frequency has residual \(2-|A(1)|^2=1\). At the other
frequencies a complex complement exists precisely when all residuals
\(96-|A(z)|^2\) are nonnegative. Choose a square root at each frequency
and apply Fourier inversion. Thus even the exact complex spectral
condition leaves 1\,583 words for the arithmetic obstructions.

\section{The census through length 50}\label{sec:census}
\subsection*{Other prime lengths}
One elimination follows by transforming the pooled correlations at any nonprincipal character $\chi$. A pair must have $|\widehat A(\chi)|^2+|\widehat B(\chi)|^2=2p+2$, so neither summand can exceed $2p+2$. At prime lengths 29 and 41 the computation archive applies the same fixed-colour disk and lens screen as in Section~\ref{sec:47}. With coordinates scaled by $S=10^6$ and $h=(p+1)/3$, each disk uses the outward integer radius $\lfloor\sqrt{2(p+1)S^2/3}\rfloor+1+2(2h-1)$ (padding $38$ at 29 and $54$ at 41) together with the three-unit lens projection margin. Exact directed-profile joins over all relative units then recover all five classes at 29 and all three classes at 41. At 41 the archive records $10{,}744{,}924$ affine deficient supports, of which $7{,}821{,}720$ yielded $1{,}447{,}116{,}017$ filled rows. Each of the three classes has size $67{,}240$. The real autocorrelations of these three classes are an outcome, not a restriction used in the search.

\subsection*{Composite lengths: count the letters before placing them}
For $d\mid n$ put $m=n/d$. At each position $j\in C_d$ record the triple of letter counts in its fibre; their sum is $m$. Its value $S_A(j)$ is the sum of the letters in that fibre. At fixed $m$, the value and the triple determine each other. Expanding products and grouping original lags by residue gives the compression identity \cite[Theorem~3]{DK}, used for ternary pairs in \cite[\S4.3]{KLW}.
\begin{equation}\label{eq:fold}
 P_{S_A}(s)+P_{S_B}(s)=(2n+2)\one_{s=0}-2m.
\end{equation}
A failed quotient can be discarded, whereas a passing quotient must be lifted. Enumerate count columns of height $m$, with the full row inventory prescribed. Join complementary correlations, frame the pairs under the common unit and independent row operations, then enumerate the arrangements of the letters above each retained pair. A quotient shift lifts to a shift at length $n$. A unit modulo $d$ lifts to a unit modulo $n$: avoid the primes dividing $n$ but not $d$ by the Chinese remainder theorem. The adjoint and exchange commute with projection. Thus every solution has an equivalent pair above its retained parent.

At length 35 the five-site columns give $1{,}841$ pair classes on $C_7$. The first nonconstant column has five distinct rotations; translation by seven permits fixing one of them separately on each row. Splitting the columns gave 456 pairs at length 35 in these frames, falling into seven orbits of size $58{,}800$, one of size $117{,}600$, and six of size $235{,}200$. At 44 the archive lifts $238{,}865$ width-11 parents through width 22 and recovers all 59 native classes.

At 38 every fibre above $C_{19}$ contains one even and one odd site. For its letters $x,y$ in that order record $S=x+y$ and $H=(x-y)/(\omega-\omega^2)$. Equal letters give $(2c,0)$; unequal letters give $(-c,\pm c)$ for the missing letter $c$. The two parity characters recover the full pair equation: the $S$ rows satisfy~\eqref{eq:fold}, and the $H$ correlations sum to $26\one_{s=0}$. The pair has 26 unequal and 12 equal columns in total. Exchange makes the first row have at most six equal columns. A common unit and a shift of the second row fix the positions of its unequal columns up to affine equivalence. On the first row we fix the positions of the equal columns up to translation and retain all relative units. When each row has six equal columns, keep the parent pairs ordered until final classification. The seven searches found $0,48,704,5508,25140,58648,82648$ pairs of $S$~rows. A shift by 19 in each row fixes its first unequal-column sign. Filling the remaining signs gave $0,0,0,0,4,12,8$ native pairs in these search frames. The full symmetry action gives five classes.

\subsection*{Proof of the census}
Table~\ref{tab:routes} specifies a finite domain at each length, including the shorter lengths at which direct enumeration is practical. A fixed-content necklace is a word of the normalized contents taken up to cyclic translation. To reproduce a necklace join, loop over all choices of the zero positions and then the one positions, and keep the least cyclic shift of each word. Join all complementary directed-count vectors, without throwing out repeated vectors. Each such word has full period: a repetition count would divide both $h-1$ and $h$. Its shifts and its mate's shifts can therefore be restored independently.

\begin{table}[tbp]
\caption{Search domains for the census. Each arrow goes from a quotient width to the next width tested. A count on a quotient precedes the test on the original words.}
\label{tab:routes}\centering\HouseTableSize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.15\linewidth}>{\raggedright\arraybackslash}p{.40\linewidth}>{\raggedright\arraybackslash}p{.36\linewidth}@{}}\toprule
$n$ & Domain of the search & Comparison or intermediate count\\\midrule
2 and 8 & Direct fixed-content row pairs & All normalized pairs\\
5, 11, 17, 23, 29, 41 & Centred deficient sets, all relative units & Exact complementary directed profiles\\
$14$ & $7\to14$ & 6 parents; also a necklace join\\
$20$ & Fixed-content necklace join & Agrees with quotient and lift\\
$26$ & $13\to26$ & 492 parents; also a necklace join\\
$32$ & $8\to16\to32$ & 3,374 parents, 7,399 middle frames\\
$35$ & $7\to35$ & 1,841 parents; all five-site arrangements\\
$38$ & $19\to38$ & Complementary $S$ rows, all sign lifts\\
$44$ & $11\to22\to44$ & 238,865 width-11 parents\\
$47$ & Centred deficient sets, all relative units & Two joins; 794 candidates, no pair\\
$50$ & $5\to25\to50$, also width $10$ & Both native tests give zero\\
\bottomrule\end{tabular}
\end{table}
\subsection*{The length-50 row}
This calculation supplies the last row of Table~\ref{tab:census}.

By Lemma~\ref{lem:normal} each row may be given contents $(16,17,17)$. At widths $5$, $10$ and $25$, equation~\eqref{eq:fold} gives peaks $82$, $92$ and $98$. Enumeration of fixed-inventory columns and their complementary lag profiles gives 904 pair frames at width five and $1{,}051{,}248$ at width ten. The latter classify a different projection from the width-$25$ parents below: ten does not divide 25.

At position $j\in C_{25}$ put the unordered pair of letters at $j$ and $j+25$. Its Eisenstein sum distinguishes all six possibilities. For each width-five frame enumerate the sequences of five such columns compatible with each ten-letter margin. On the residue $r\bmod5$, the maps $j\mapsto(1+10t)j+10s$ rotate the five columns by $2(s+tr)\bmod5$. A constant sequence requires a width-five value with squared norm 25 or 100. Four such residues would already exceed the pooled peak 82. Thus each row has two residues on which a rotation acts freely; specifying their least rotations fixes $s,t$ uniquely. When two separately anchored rows are joined, all five relative units $1,11,21,31,41\bmod50$ must be tried. The width-five frames use only the width-five fold, which follows from the width-25 fold by summing over residue classes modulo five, and taking the Fourier transform of the exact width-25 equation~\eqref{eq:fold} gives $|\widehat S_A(\chi)|^2+|\widehat S_B(\chi)|^2=102$ at every nontrivial character $\chi$ of $C_{25}$. Thus every normalized pair with an exact width-25 fold, not only a native Legendre pair, has single-row Fourier power at most 102 at every primitive character of $C_{25}$ and sits, up to equivalence, above a retained parent. The archive adapts an earlier column lift and traverses all 904 frames with its own width-25 parents. Its integer $Q_{20}$ ($2^{20}$) root tables incur at most one unit error per coordinate per native letter. The coarse $Q_9$ ($512$) screen rounds each letter to within $\tfrac12$ $Q_9$ unit, giving Euclidean error over 50 symbols below $\sqrt{2}\cdot 50(\tfrac12+2^{-11})<36$ $Q_9$ units and padded squared radius $(\lceil 512\sqrt{102}\rceil+36)^2$. The fine $Q_{20}$ test rejects a row only when $\max(|x|-50,0)^2+\max(|y|-50,0)^2>102\cdot 2^{40}$. An exact lag comparison on each candidate includes the nonprimitive lags $5$ and $10$ and their negatives.

Across the 904 frames, $1{,}641{,}451$ width-$25$ parents supplied $1{,}641{,}451$ admissible relative-unit alignments. A second parent generator, using a different construction and choice of anchors, reproduced every literal parent and relative-unit mask after transport to the same convention. The two generators share the compressed input catalogue and the certified spectral bounds; matching counts alone would not identify their output sets.

The only remaining choice is which of two unlike letters goes first in an antipodal pair. Of the 50 columns on the two rows, exactly 34 are unlike: such a column contributes one to the peak 98 and an equal-letter column contributes four. Each row has at least one unlike column since 17 is odd. Its own shift by 25 reverses all its orientations at once, so one orientation per row may be fixed, not one per column.

Two native computations use this common parent stream. The first groups the orientations by width-ten frame and exhausts two disjoint sets of sizes $5{,}527$ and $1{,}045{,}721$. Together they contain all $1{,}051{,}248$ frames. Testing the odd native lags, including the midpoint 25, suffices: each folded width-$25$ lag gives the sum of its odd and even constituents. The second computation covers the complete parent stream directly. For $D(X)=\sum_{j=0}^{24}(A(j)-A(j+25))X^j$, the autocorrelation product $D(X)\overline{D}(X^{-1})$ modulo $X^{25}+1$ gives the \emph{differences} of the antipodal native lags (read lag $s$ at $X^{-s}$); the folded equation gives their sum. The required pooled negacyclic correlation is 102 at zero and zero elsewhere. The second method checks the resulting sign choices, with exact integer comparison of the survivors. Both native counts are zero. Every putative pair would occur above a retained parent, so none exists.
A separately written reconstruction recovered both compressed catalogues. A check on two width-five frames ran both native methods on all 1,025 width-25 parents within those frames, with one relative unit for each parent. Both methods found zero pairs. The supplement details these checks. The two complete native computations give zero across all 904 frames.

The source supplement does not repeat either native computation. Its ledger reader checks the recorded split of the width-ten frames into $5{,}527$ and $1{,}045{,}721$ and the zero count of each part. It supplies all $1{,}641{,}451$ parents, though not their generators, and the replay in the proof of Proposition~\ref{prop:fifty-moduli} shows that no orientation above them satisfies the native equations modulo eight. The archive run also finds no pair and can be repeated from the deposit.

\subsection*{Two congruences and one Fourier coefficient}
Write $E=\mathbb Z[\omega]$. For a pair of exponent words put
$R_s=P_A(s)+P_B(s)+2$ at $s\ne0$, and set $R_0=0$. Working modulo $m$
means that both coefficients of $R_s$ in the basis $1,\omega$ are
divisible by $m$. An exact fold of width $d\mid n$ means that
$\sum_{s\equiv r\bmod d} R_s=0$ for every $r\bmod d$.

\begin{lemma}[A ternary correlation modulo three]\label{lem:permutation-three}
Let $A$ be any word of cube roots on a finite set $I$ and let $\sigma$
be any permutation of $I$. Then
$\sum_{j\in I}A(j)\overline{A(\sigma j)}\equiv |I|\pmod{3E}$.
\end{lemma}
\begin{proof}
Put $\epsilon=\omega-1$. In $E/3E$ one has $\epsilon^2=0$, so
$\omega^a=1+a\epsilon$. If $A(j)=\omega^{a_j}$, the coefficient of
$\epsilon$ in the sum is $\sum_j(a_j-a_{\sigma j})=0$.
\end{proof}
In particular every native discrepancy at an admissible length belongs
to $3E$, even before one imposes any quotient condition.

Of the two folds, the count of 39 classes below uses only width 25, alongside the native congruences modulo four. Adding the width-ten fold eliminates all 39.
\begin{proposition}[A sharp modular obstruction at length 50]\label{prop:fifty-moduli}
With each row sum fixed at $-1$, no pair of length-50 words satisfies
the exact folds of widths 10 and 25 and all native lag equations modulo
four. Modulo two there is a pair satisfying every proper fold.
Above the complete width-25 parent list, the native equations modulo
four admit 39 natural classes, comprising $15{,}600{,}000$ ordered
pairs with these row sums. None survives modulo eight.
\end{proposition}
\begin{proof}
Choose an orientation of the two letters above each site of $C_{25}$.
Put $D_j=A(j)-A(j+25)$ and extend by $D_{j+25}=-D_j$, with the
same convention on the second row. A swap changes the sign of $D_j$.
On an exact width-25 parent, $R_{s+25}=-R_s$. For $1\le s<25$ the
pooled correlation of the two difference rows, summed over one half
of the clock, is $R_s-R_{s+25}=2R_s$. Each of its two coefficients is
of the form
\[
   \sum_{ij}c_{ij}(-1)^{x_i+x_j}
      = C-2\sum_{ij}c_{ij}(x_i\mathbin{\oplus}x_j),
      \qquad C=\sum_{ij}c_{ij}.
\]
Fix one sign per row by its half-period shift. Write $T=\sum_{ij}c_{ij}(x_i\mathbin{\oplus}x_j)$.
Divide $C-2T$ by two to get $T\equiv C/2\pmod 2$. Solving the resulting affine system over all
$1{,}641{,}451$ aligned parents leaves $420{,}295{,}168$ orientation
assignments. Testing the next bit in both coordinates leaves just 40 anchored pairs.
One reader computes the signed sums above. A second swaps letters in
the words themselves and counts the three directed differences at the
original lags. They agree on every class count and all forty ordered pairs.

Two of the 40 anchored pairs are equivalent under the action of
Section~\ref{sec:intro} preserving the row sums (the ``natural classes''
above). Each of the 39 classes has the
maximum orbit size $50^2\cdot20\cdot 2^3=400{,}000$ under the action
preserving the row sums. For each of the 40 pairs the gcd of the 98
integer discrepancy coefficients is exactly 12. Thus modulo 12 gives
the same pairs and modulo eight gives none. The factor three follows
already from Lemma~\ref{lem:permutation-three}.

One frequency detects the incompatibility with width ten. In
$\mathbb F_{31}$, take $\eta=5$ of order three and $t=15$ of order ten.
For an exponent word $a$ evaluate
\[
   F_{\eta,t}(a)=
   \left(\sum_{j} \eta^{a_j}t^j\right)
   \left(\sum_{j} \eta^{-a_j}t^{-j}\right).
\]
An exact width-ten fold forces $F_{\eta,t}(a)+F_{\eta,t}(b)=102$ in
$\mathbb F_{31}$: multiply out and group lags by their residues modulo
ten. (Equivalently, in $(\mathbb Z/31\mathbb Z)[\omega]$, the root
$27+10\omega$ evaluates to $15$ and $29\equiv15^{-1}$ under
$\omega\mapsto 5,25$.) All forty pairs fail this test at each of $t,t^3,t^7,t^9$.
These four powers include every image under time decimation and,
by inversion, under common conjugation. Shifts, row exchange and
individual adjunction preserve the pooled value.

For sharpness, the following exponent words have the stated contents,
pass the exact folds at $1,2,5,10,25$, and satisfy all native equations
modulo two:
\[
\begin{array}{l}
\mathtt{10010221002210121020122011001122022210112120021120}\\
\mathtt{11121222200012120212210022211010102120002002011011}.
\end{array}
\]
Their discrepancy coefficients have gcd six. The supplement supplies
the full parent stream, both readers and the forty surviving pairs.
\end{proof}

There is also a short polynomial certificate for an entire parent
without enumerating its orientations. After the linear sign equations
are solved, each next bit is a polynomial of degree at most two over
$\mathbb F_2$. An identity expressing $1$ as a sum of these polynomials
times monomials excludes every solution. For the 420 aligned parents
in width-five class 150, the linear equations leave nine free bits
in 416 cases and ten in four. All $217{,}088$ assignments fail modulo
eight in the difference equations, equivalently modulo four in the
native equations. For the first parent, a cubic polynomial identity
excludes every orientation, with both rows free to change. Lean proves the exact native exclusion on this fibre.

\begin{proof}[Proof of Theorem~\ref{thm:census}]
Lemma~\ref{lem:normal} supplies the full source inventory in every row of Table~\ref{tab:routes}. At prime lengths the directed-profile and relative-unit join covers every mate. In the quotient searches each frame is examined above the corresponding parent, with all refinements allowed; a frame with no successful lift contributes nothing. At 38 the parity equations above recover exactly the two components of the original autocorrelation. Direct enumeration and necklace joins cover their sources by construction. Test every surviving word pair by~\eqref{eq:counts}, and identify it by the least frame. At length 50 the width-ten frame search tests the odd native lags, while the width-25 parent search tests the differences of antipodal lags. Both exhaust the same parents. The resulting lists and their ordered orbit sizes give Table~\ref{tab:census}. Independently testing the supplied representatives confirms existence and the orbit sums. The full traversals establish the upper bounds. Every admissible length below 47 has a supplied representative; the full search at 47 gives none. The archive reproduces the orbit list at every length in the table (Section~\ref{sec:evidence}).
\end{proof}

\section{The length-56 exclusion and integral complements}\label{sec:56}
\begin{theorem}[Length $56$, computer-assisted]\label{thm:56}
There is no cyclic ternary Legendre pair of length $56$.
\end{theorem}
At $n=56$ the row contents are $(18,19,19)$ and the nonzero-lag target in counts is $(36,38,38)$. We give the search domain and its finite results separately. A pair can satisfy all proper quotient tests at once without satisfying the original equation.

\subsection*{What the proper quotients cannot see}
Read each line as one 56-letter exponent word:
\[
\begin{array}{l}
\mathtt{22210112112022100200001202112222110012200210100112101021},\\
\mathtt{22212020111122210120212211022012101102010001220102100001}.
\end{array}
\]
Both have the prescribed contents. At every proper width $d=1,2,4,7,8,14,28$, the folded correlations satisfy~\eqref{eq:fold}. At every lag of the original words both coefficients of the discrepancy from the target are even. Yet at lag two the pooled counts are $(34,36,42)$, giving $-8-6\omega$ instead of $-2$. One can check these assertions by counting the differences in~\eqref{eq:counts} and summing by residue. Even the combination of exact proper quotients with a test modulo two thus misses an error visible in the original words.

The obstruction modulo eight also applies to the entire width-28 parent
of these two words. Here the modulus is eight for the signed differences,
equivalently four for the native discrepancies on this exact parent. At each site retain the unordered pair of letters at
$j$ and $j+28$, and allow all these pairs to be reordered independently
on both rows. The sign equations above, now with $D_{j+28}=-D_j$, give
a cubic identity over $\mathbb F_2$ equal to $1$. Thus no ordering of
this parent gives a Legendre pair. Lean proves this exact native exclusion.

\subsection*{Seven columns}
Consider widths $d=7,14,28,56$ in this order. The respective pairs of targets (peak, nonzero lag) in~\eqref{eq:fold} are $(98,-16),(106,-8),(110,-4),(112,-2)$. A height-eight column has $\binom{10}{2}=45$ possible triples. Its Eisenstein norm is positive and $1\pmod3$ since its value is congruent to $8$ modulo $1-\omega$. Hence the smaller row energy (sum of the seven column norms) belongs to $7,10,\ldots,49$ and the larger is its complement to 98. For each possibility, enumerate all seven columns with the given contents and energy. Splitting the positions into sets of three and four makes the inventory test a join of their partial sums.

On the higher-energy row one may use all affine time maps; the lower-energy row then uses translations only. The common unit putting the first row in the chosen form acts on the other row as well, and its image is still in the lower list. Equal energies use both complete lists without a strict ordering of partners. Integer correlation comparisons at lags $1,2,3$ suffice by conjugacy.

The $39{,}884$ canonical seven-column frames exhaust the input to the first doubling. Section~\ref{sec:signed} compares their expanded orbits with an independent enumeration in each energy stratum.
\subsection*{What has to be tried in one lift}
Above a parent column $p=(a,b,c)$ of even height $m$, choose a triple $l$ of height $m/2$ with $0\le l\le p$ componentwise. Put $l$ at $j$ and $p-l$ at $j+d$. These are exactly the refinements of that column; the choices across columns form a Cartesian product. Write $b(p)$ for the number of choices. On each row, translation by $d$ interchanges all the splits. Since the letter $\omega$ occurs 19 times, some column has an odd entry. In the first such column the two child triples cannot coincide. Fix their order there and leave all other columns unrestricted. This leaves exactly
\[
                    \tfrac12\prod_{j\in C_d}b(p_j)
\]
row choices. The two rows fix their orders independently. Enumerating both lists and joining complementary correlation profiles therefore retains a representative of every pair above the parent.

Put $L_j,R_j$ for the Eisenstein values of a split and $D_j=L_j-R_j$. The even characters of $C_{2d}$ see the parent $L+R$; an odd character with value $z$ at 1 sees $\sum_jD_jz^j$, since $z^d=-1$. Its pooled power must be 114. The first width-14 calculation checks this condition with exact negacyclic correlations. At the two larger widths the primary generic calculation joins on the two Eisenstein coefficients at lags 1 through 4 modulo 256. It checks every matching entry with exact integers.

The reference calculation instead evaluates in $\F_{65521}$, which has roots of orders $3$ and $2d$. At each chosen odd frequency it multiplies the evaluation by the evaluation with \emph{both} roots inverted. A true pair gives complementary values of pooled power 114 modulo 65521. It checks every matching entry with exact integers. Both modular keys are necessary conditions. The final tests include all directed lags, including the nonunits. The integer comparison uses
\[
 (x+y\omega)\overline{(v+w\omega)}
       =x(v-w)+yw+(yv-xw)\omega.
\]

\subsection*{The finite exclusion}
Lifting the $39{,}884$ seven-column frames gave $51{,}314{,}257$ exact pairs before identifying equivalent records and $51{,}170{,}937$ frames on $C_{14}$. The 157 comparison intervals together covered the entire input and agreed with the first computation on the literal output multisets. For the last two lifts split the $C_{14}$ list using its folded $C_7$ correlation. First take the frames with $P(2s)=P(s)$ at all $s$ on one folded row. Next take those with real $P$ outside the first set. Either predicate holds on one folded row if and only if it holds on the other, by~\eqref{eq:fold}. Table~\ref{tab:last} gives the three sets of parents. In each set the search includes every native refinement of each parent.

\begin{table}[tbp]
\caption{Last two lifts at length 56. The first two width-28 counts are distinct unordered literal pairs within each interval, summed over intervals. The third counts canonical pairs within each source interval before summing.}
\label{tab:last}\centering\HouseTableSize
\begin{tabular}{lrrr}\toprule
Folded $C_7$ condition & $C_{14}$ frames & $C_{28}$ inputs at 56 & $C_{56}$ pairs\\\midrule
$P(2s)=P(s)$ &20,086&11,010&0\\
Real, outside the first set &126,578&64,486&0\\
Neither &51,024,273&12,594,667&0\\\bottomrule
\end{tabular}
\end{table}

The sorted union of the three input lists agreed with the full $C_{14}$ list. In the third set the middle lift gave $25{,}189{,}650$ literal outputs before the within-interval reduction. The primary search exhausts all $6{,}247$ native intervals in the third set. A separate comparison covers $737$ by native enumeration, $5{,}506$ by matching their complete $C_{28}$ inputs to batches whose native outputs the primary search recorded, and four by separate comparisons. Two of these four repeat the middle lift and check its native endpoint. A third compares the width-28 output by a split-prime calculation on literal words, and the fourth uses packed odd-character counts. Direct final searches covered all descendants in the first two sets. The three searches gave zero native pairs.
The source supplement does not contain the programs of these lifts. For the third set it keeps the recorded counts of Table~\ref{tab:last} for each of the $6{,}247$ batches and two width-14 input batches, which its reader checks at width 14 without lifting them. The modular test below repeats both exceptional sectors and four generic batches from their width-28 inputs. The archive run extends the earlier GPU doubling code and generates its own inputs. It lifts all $39{,}884$ seven-column frames through widths 14, 28 and 56, finds no pair, and can be repeated from the deposit.

\begin{proof}[Proof of Theorem~\ref{thm:56}]
A putative pair can be normalized by Lemma~\ref{lem:normal}, folded to width seven, and moved over one of the enumerated frames. At each doubling the complete set of splits contains a representative of its child. That child passes every necessary filter and every exact test. Its width-14 frame lies in exactly one row of Table~\ref{tab:last}, which would therefore have a nonzero last entry. All three entries are zero.
\end{proof}

\subsection*{Arithmetic tests for the surviving words}
The two exceptional sectors admit a sharper test. Above all $11{,}010$
width-28 parents in the doubling-invariant sector, $5{,}640{,}192$
anchored orientations satisfy the native equations modulo two and none
satisfies them modulo four. Above all $64{,}486$ parents in the real
sector, the corresponding counts are $33{,}036{,}288$ and four.
The four orientations belong to a single class under the action of Section~\ref{sec:intro} restricted to pairs with both row sums $-1$. Each has
discrepancy gcd 12 and fails the order-eight Fourier test
$F_{8,10}(a)+F_{8,10}(b)=114$ in $\mathbb F_{73}$ (equivalently via the
Eisenstein root $50+68\omega$, which maps to $10$ and $22\equiv10^{-1}$
under $\omega\mapsto8,64$), also at the other
three primitive powers of $10$. With an exact width-eight fold, this
sector is therefore empty already modulo four. Two programs independently
checked four specified generic batches. Their $10{,}968$ width-28
inputs leave $5{,}612{,}032$ orientations modulo two and zero modulo
four. The unrestricted conclusion for the generic sector uses the
full native computation in Table~\ref{tab:last}.

\begin{lemma}[Lags that decide twice a known width]\label{lem:double-width}
Let \(h\ge1\) and \(2h\mid n\). Suppose two ternary words of length
\(n\) satisfy the pooled lag equations at width \(h\). They satisfy all
the equations at width \(2h\) if and only if they satisfy those at
lags \(0,1,\ldots,\lfloor h/2\rfloor\).
\end{lemma}
\begin{proof}
Write \(D_d(r)\) for the sum, over native lags congruent to \(r\bmod d\),
of the pooled correlation minus its target. Splitting the residue
class in two gives
\(0=D_h(r)=D_{2h}(r)+D_{2h}(r+h)\).
Reversing the lag conjugates the correlation, so
\(D_{2h}(-r)=\overline{D_{2h}(r)}\).
Thus a zero propagates under translation by \(h\) and under negation.
Their orbits on the \(2h\) residues have representatives
\(0,1,\ldots,\lfloor h/2\rfloor\).
\end{proof}

\begin{corollary}[How many quotient lags detect the survivors?]\label{cor:quotient-lags}
For the forty anchored length-50 pairs of Proposition~\ref{prop:fifty-moduli},
testing the width-ten lags \(0,1,2\) rejects every pair. No two
width-ten lags suffice. The four anchored length-56 survivors modulo four in the real
sector have pooled width-eight energy \(52\). Every length-56
Legendre pair would have pooled width-eight energy \(100\).
\end{corollary}
\begin{proof}
The forty pairs are the anchored pairs in the proof of Proposition~\ref{prop:fifty-moduli}. Each satisfies the exact width-25 fold, hence the width-five equations: since \(5\mid25\), summing the width-25 equations over residues modulo five gives them. Lemma~\ref{lem:double-width} therefore reduces the width-ten test to lags \(0,1,2\). The lemma proves sufficiency, not independence; when \(2h=n\), for instance, its lag-zero equation holds for every pair. That no two lags suffice for these pairs is the following finite check. For each of the forty pairs at least one
sum at \(0,1,2\) is nonzero. For every choice of two residues there
is a listed pair for which both sums vanish. The supplement recomputes
these sums directly from the ten compressed entries of each row.

For the energy statement write \(S_r=\sum_{j\equiv r\pmod8} A(j)\)
and similarly \(T_r\) for the second row. Expanding
\(\sum_r(|S_r|^2+|T_r|^2)\) collects exactly the lags in the kernel
of \(C_{56}\to C_8\). A true pair contributes \(112\) at zero and
\(-2\) at each of the other six kernel elements, giving \(100\).
For every one of the four listed pairs the same sum is \(52\).
In fact the only discrepancies in the width-eight correlation are
\(-48\) at zero and \(48\) at four.
\end{proof}

\begin{proposition}[Individual words above the even-length parents]\label{prop:even-single}
The forty anchored pairs in Proposition~\ref{prop:fifty-moduli}, above the exact width-25 parents at length 50, contain 79 distinct words. The four anchored pairs above the real-sector parents at length 56 that survive the native tests modulo four contain eight distinct words. None of these 87 words has a ternary mate.
\end{proposition}
\begin{proof}
For a coefficient row \(v\) put
\(\|v\|^2=\sum_j v_j\overline{v_j}\).
If \(A,B\) form a pair and \(\sum_j v_j=0\), then
\[
                \|Av\|^2+\|Bv\|^2=2(n+1)\|v\|^2 ,
\]
where products are cyclic convolutions. To see this, multiply
\(AA^*+BB^*=2(n+1)-2J\) by \(vv^*\) and read the coefficient
at zero. Since both energies are nonnegative, a single \(v\) with
\(\|Av\|^2>2(n+1)\|v\|^2\) excludes every mate for \(A\).

At length 50 take the probe \(v_j\) to be the sixth root of unity
nearest to \(\exp(2\pi i k j/50)\). More precisely, its exponent
relative to \(1+\omega\) is
\(\lfloor(12kj+50)/100\rfloor\bmod6\).
For each of 78 of the 79 words the supplement specifies an odd \(k\)
whose convolution energy \(\|Av\|^2\) exceeds \(5\,100\). Each probe has sum zero and energy 50, and every convolution is
computed exactly in \(E\). Among those 78 listed choices, the smallest energy is
\(5\,118\), above the permitted \(2\cdot51\cdot50=5\,100\).
For the last word \(A(-1)=1+8\omega\), of norm 57.
A mate would have norm \(102-57=45\) at \(-1\). The inert prime
5 occurs in 45 to odd order, which rules out an Eisenstein norm.

The last word admits a complementary row over the complex numbers. The probes above exclude the other 78. Write \(C=A^{64}\) in \(E[T]/(T^{50}-1)\), using cyclic convolution.
Six squarings give \(5\cdot50\sum_j|C_j|^2<4\cdot102^{64}\).
For any fiftieth root \(z\), Cauchy--Schwarz gives
\[
       |A(z)|^{128}=|C(z)|^2\le50\sum_j|C_j|^2<102^{64}.
\]
Thus \(102-|A(z)|^2>0\) at all nontrivial frequencies.
At the trivial frequency the required residual is \(2-|A(1)|^2=1\).
Taking square roots at these frequencies and applying the inverse
Fourier transform constructs a complementary row with complex
coefficients. The norm \(45\) proves that no complementary row can
have Eisenstein integer coefficients.

For the eight length-56 words, use the two eighth roots
\(472+42\omega\) and \(57+487\omega\) modulo \(23^2\).
For each word \(A\), one root \(z\) gives
\(114-A(z)\overline{A(z)}=483=21\cdot23\bmod23^2\).
Both roots satisfy \(z^{56}=1\), \(z\bar z=1\) and \(\sum_{j=0}^{55}z^j=0\)
in \((\Z/23^2\Z)[\omega]\), so at the inert prime 23 the same norm
argument as Lemma~\ref{lem:inert-mate} (with 114 in place of 96)
again excludes every mate. In fact all eight words also exceed the complex
Fourier cap 114. The rational interval test used at length 47 checks
this directly. The exact parent and orientation counts
specify where these individual obstructions apply.
\end{proof}

\subsection*{Integral factors at native length}
Can an empty ternary length acquire a pair if one row may take
arbitrary Eisenstein integer values and the zero-lag equation is kept?
At length 50 the answer is still no. The reason is a rigidity property
of the integral autocorrelation equation.

\begin{theorem}[Reconstruction of a ternary mate]\label{thm:factor-reconstruction}
Write \(E=\mathbb Z[\omega]\), \(\lambda=1-\omega\), and let
\(A\) be a ternary word on \(C_n\). An integral complementary factor
is an arbitrary \(X\in E[C_n]\) satisfying
\[
                  AA^*+XX^*=2(n+1)-2J,\qquad
                  J=1+T+\cdots+T^{n-1}.
\]
If every coefficient of \(X\) is \(1\bmod\lambda\), then \(X\)
itself is a ternary mate. Suppose \(n\equiv2\pmod3\).
If the coefficients of \(X\bmod\lambda\) are invariant under some
reflection \(j\mapsto c-j\), then either \(X\) or \(-X\) is a
ternary mate. The same conclusion holds for every integral
complementary factor if \(n\equiv2\pmod3\) and \(3^d\equiv-1\pmod n\) for some \(d>0\).
In particular a length-50 word has a ternary mate if and only if it
has an integral complementary factor.
\end{theorem}
\begin{proof}
The zero lag gives \(\sum_j |X_j|^2=n\). Nonzero Eisenstein integers
have norm at least one. If all coefficients have residue one,
every coefficient must therefore be a unit. Of the six units, precisely
\(1,\omega,\omega^2\) have residue one. The same argument applies to
\(-X\) if all residues are minus one.

To show that the coefficients have a common nonzero residue, write \(f=X\bmod\lambda\)
in \(\mathbb F_3[C_n]\), and let \(f^\rho(T)=f(T^{-1})\).
Conjugation is trivial on \(E/\lambda E=\mathbb F_3\), so \(X^*\) reduces to
\(f^\rho\). As \(A\bmod\lambda=J\), \(J^2=nJ\) and \(n\equiv2\pmod3\),
the factor equation gives \(ff^\rho=2J\). A multiple of \(J\) has constant coefficients,
and remains a multiple of \(J\) after multiplication by any element.

If the residues have the stated reflection, \(f^\rho=T^{-c}f\), so
\(f^2=2J\). Since \(3\nmid n\), choose \(e>0\) with \(3^e\equiv1\pmod n\).
Frobenius gives \(f^{3^e}=f\). Since \(3^e\ge2\), this expresses
\(f\) as a multiple of \(f^2\), hence of \(J\).
In the other case put \(Q=3^d\). Frobenius gives
\(f^Q=f^\rho\) and \(f^{Q^2}=f\). Now \(f^{Q+1}=2J\) and
\(Q^2\ge Q+1\), so again \(f\) is a multiple of \(J\).
Since \(ff^\rho=2J\), the constant is nonzero. At length 50 the congruence
\(3^{10}\equiv-1\pmod{50}\) gives one direction of the equivalence, and any
ternary mate is already an integral factor.
\end{proof}

Thus, by Theorem~\ref{thm:census}, at length 50 no ternary word has
an integral complementary factor. For each of the 79 words in
Proposition~\ref{prop:even-single}, the individual exclusion
already rules this out.

At 47 and 56 the residue
equation alone allows nonconstant rows. At 47 take the indicator of
the nonzero squares. Its autocorrelation is 23 at zero and 11
elsewhere, both \(2\bmod3\). At 56 repeat
\((0,0,1,0,2,2,1,2)\) seven times. Its cyclic autocorrelation is
again \(2\bmod3\) at all lags. These examples satisfy just the
residue equation.

The distinction already occurs at length eight. The word with exponents
\(\mathtt{01021122}\) has the integral complementary factor
\[
 (0,0,\omega^2,-2-\omega,1+\omega,-1,1,1+\omega).
\]
It has no ternary mate. Write \(R(s)=P_B(s)\) for the periodic autocorrelation of a putative mate \(B\). It would satisfy
\(R(4)=-4\) and \(R(1)=R(3)=-1\). The first equality forces every
antipodal pair of letters to differ. Put
\(D_j=(B_j-B_{j+4})/(\omega-\omega^2)\) for \(0\le j<4\);
each \(D_j\) is a sixth root of unity. Expanding the differences gives
\[
  R(1)-R(5)=3(D_0\bar D_1+D_1\bar D_2+
                       D_2\bar D_3-D_3\bar D_0).
\]
The four signed terms in parentheses have product \(-1\). Modulo
\(\lambda\) they are four signs with an odd number of minus signs.
Their sum is \(2\) or \(-2\), nonzero modulo three. But
\(R(5)=\overline{R(3)}=R(1)\), a contradiction.

\section{What the quotient equations determine}\label{sec:signed}
A quotient row records a histogram of the letters at each site. Allowing signed counts makes it possible to count companions using norms and congruences. At width eleven, even an integral solution of the norm equation with right-hand side $4$ can fail to give a companion with the prescribed totals (Proposition~\ref{prop:eleven-residue}). The nonnegative counts describe actual histograms. A native lift still requires arranging their letters to satisfy the individual lags.

At height eight, the supplement gives residue calculations for the first five energy strata of the seven-column atlas. Their counts specify how many quotient pairs in those strata enter the length-56 lifting problem. A centred row has first moment zero modulo seven for its deficient colour. We choose the two origins independently. Theorem~\ref{thm:c7-signed-local-global} answers a different question at every admissible height: given one seven-column histogram, how many signed companions have the required inventory and lags?

\subsection*{Seven-column arithmetic}
\par At energy seven every column is a permutation of $(2,3,3)$, so the deficient colours occur three, two and two times. There are 30 centred rows. A Fourier norm modulo $41^2$ excludes twelve. The remaining eighteen reduce to two representatives by common time scaling and an adjoint. For these, Fourier congruences in characteristics $44{,}029$ and $1{,}927{,}130{,}941$, respectively, constrain the energy-$91$ partner to integer lattice points; each candidate satisfying the energy bound and the linear inventory equations has a negative column count. It follows that no pair at length 56 can project to the energy-$7/91$ stratum, whatever the origins of its rows.\par

At energies $10$ and $88$ the seven-column test is no longer empty. Put the energy-$10$ row first and centre each row separately. There are 150 candidate low rows; pairing them with all possible high rows leaves exactly 96 ordered pairs satisfying the seven correlation equations. Restoring both origins gives $49\cdot96=4{,}704$ pairs. The centred list splits into sixteen orbits of six under common time scaling, or four orbits of 24 if each row may also be conjugate-reversed independently. Each projected frame can be filled by two normalized length-$56$ words with those columns; the folded equations do not certify the individual native lags.\par

At energies $13$ and $85$, put the energy-$13$ row first. The 523 centred possibilities for this row give exactly 276 ordered centred pairs satisfying all seven quotient equations, or $49\cdot276=13{,}524$ with arbitrary origins. Common time scaling gives 48 classes: 44 of size six and four of size three. Allowing independent conjugate reversals gives twelve classes: eleven of size 24 and one of size twelve.\par

At $16/82$ there are exactly 1,776 centred pairs, or $49\cdot1{,}776=87{,}024$ at arbitrary origins, with the smaller energy first. Common time scaling gives 296 orbits of six. With both conjugate reversals there are 73 orbits of 24 and two of twelve. A second description distinguishes arithmetic possibilities from actual column inventories. The $1{,}620$ candidate low rows form 137 orbits under time scaling and conjugate reversal. An inert-prime test excludes 63 of these orbits. For representatives of the 74 remaining orbits, the high histograms lie in 127 affine integer grids. If a column contains $a,b$ letters of the first two colours, use coordinates $(7a-18,7b-19,7(a+b)-37)$. In every grid the minimum total squared length is $2{,}674$, attained by exactly seven translates of one histogram. In 75 grids this histogram has no negative count and gives one of the 75 distinct classes above. In the other 52, the smallest bin is $-1$ in 47 grids and $-2$ in five. These are exact integer checks, not native lift tests.

Table~\ref{tab:seven-energies} gives the counts at all fifteen energies.
\begin{table}[tbp]
\caption{Ordered centred pairs on seven sites, indexed by the smaller energy $E$. The lower-energy row is first.}
\label{tab:seven-energies}
\centering\HouseTableSize
\begin{tabular}{lrrrrrrrr}\toprule
$E$&7&10&13&16&19&22&25&28\\
Count&0&96&276&1,776&4,860&7,444&20,976&35,184\\\midrule
$E$&31&34&37&40&43&46&49&\\
Count&45,960&85,848&126,816&121,896&202,620&208,260&185,494&\\\bottomrule
\end{tabular}
\end{table}
Only $7/91$ is empty. Count both shore orders below $49$, but not twice at $49/49$: this gives 1,909,518 ordered centred pairs, or $49$ times as many, 93,566,382, at unrestricted origins.

One integer program traverses the column triples using exact remaining inventory and energy; a second joins three columns to four by complementary counts and first moment. Their independently computed lag profiles give identical sorted literal rosters in every stratum. An independent check starts from 39,884 canonical seven-column frames. It centres each row by the first moment of the counts of its deficient colour. A shift by one changes that moment by $18$ up to sign, which is a unit modulo seven. Expanding their disjoint orbits under common time scaling and independent conjugate reversals, with row exchange at equal energy, reproduced every literal pair in the fifteen lists. This checks the complete \emph{projected} census, not the native length-$56$ search.

The first four strata together give 2,148 centred pairs with the smaller energy first. Proposition~\ref{prop:energy-nineteen} gives an independent residue-field and residue-ring proof for the fifth stratum, bringing this five-stratum total to 7,008 centred pairs (343,392 at arbitrary origins). None of the surviving signatures is asserted to lift to a native length-$56$ pair.\par

At this stage even the origin of a row is arbitrary. Shifting a histogram or multiplying it by a sixth root preserves its quotient autocorrelation, and Lemma~\ref{lem:quotient-unit-rigidity} shows that no further unitary operations exist once constant words are removed. To count companions with the same autocorrelation, we first establish that rigidity.
 The following fact explains why a single autocorrelation seed can determine an entire integer fibre. It applies to every finite time group, including nonabelian ones.
\begin{lemma}[Unitary classes modulo constant words]\label{lem:quotient-unit-rigidity}
Let $G$ be a finite group and let $E=\mathbb Z[\omega]$, where
$\omega^2+\omega+1=0$. Set $\Omega=\sum_{g\in G}g$ and give
$R=E[G]/E\Omega$ the involution induced by conjugating coefficients
and inverting group elements. If $u u^*=1$ in $R$, then
$u=[\eta g]$ for some $g\in G$ and $N(\eta)=1$.
\end{lemma}
\begin{proof}
Lift $u$ to a word with coefficients $c_i\in E$, and put $n=|G|$.
Its product with its adjoint is $1+t\Omega$ for some $t\in E$.
The identity coefficient is $\sum_iN(c_i)$, and the augmentation is
$N(\sum_i c_i)$. Consequently
\[
 \sum_{\{i,j\}\subseteq G,\ i\ne j} N(c_i-c_j)
 =n\sum_iN(c_i)-N\!\left(\sum_i c_i\right)
 =n(1+t)-(1+nt)=n-1.
\]
For $n>1$ the coefficients are not constant. Choose a coefficient value
occurring $k$ times, $0<k<n$. Its $k(n-k)\ge n-1$ cross pairs each
contribute at least one. Equality throughout gives $k=1$ or $k=n-1$,
no further unequal pairs, and a unit difference. Subtracting the constant
word leaves one exceptional coefficient $\eta$ with $N(\eta)=1$.
For $n=1$ the quotient is the zero ring and the assertion is immediate.
\end{proof}

\begin{corollary}[A seed criterion for a companion fibre]\label{cor:seed-fibre}
Let $n=|G|$. Suppose $H,Y\in E[G]$, $YY^*=HH^*$, and $[Y]\in[H]R$.
Assume left multiplication by $[H]$ is injective over $\mathbb Q$ on
$R\otimes_\mathbb Z\mathbb Q$. Then $Y=\eta Hg+s\Omega$ for
$g\in G$, $s\in E$, $N(\eta)=1$. If $n\ge3$ and
$\mathrm{aug}(H)=\mathrm{aug}(Y)=-1$, then $\eta=1$ and $s=0$.
\end{corollary}
\begin{proof}
Write $[Y]=[H]u$. Then $[H](uu^*-1)[H]^*=0$. Right multiplication by
$[H]^*$ is injective by the involution, and $R$ is a free abelian group:
one coefficient can be set to zero by subtracting a constant.
Cancelling gives $uu^*=1$ in $R$, so Lemma~\ref{lem:quotient-unit-rigidity} applies.
Under the additional normalization $ns=\eta-1$. As the Eisenstein
units have complex absolute value one, $|\eta-1|\le2$ while a nonzero
$ns$ has $|ns|\ge n$.
\end{proof}

The integral-ideal condition matters. On $C_3$ the real words $(-2,0,1)$ and $(-2,1,0)$ have identical autocorrelation and both sum to $-1$. The first is rationally regular in the quotient, but the second is not its translate and so is not an integral multiple modulo constants. For $n\ge3$ both conclusions extend to the ring of integers of a CM or totally real field, with complex conjugation or the identity, respectively. Average the squared-distance identity over all embeddings. A nonzero difference has mean squared modulus at least one by its integral norm; there are already $n-1$ unequal pairs, so equality leaves one exceptional site. Its difference has modulus one in every embedding by the distance identity, hence is a root of unity by Kronecker. For the normalized seed the same cancellation gives $nc=\eta-1$; then $|\sigma(c)|\le2/n<1$ for every embedding, forcing $c=0$.

\begin{lemma}[A residue-index test for a principal ideal]\label{lem:residue-index}
Let $R$ be a commutative ring free of finite rank over $\mathbb Z$,
and let $\Phi:R\to\prod_i k_i$ be a surjective ring homomorphism to
a finite product of finite fields. If $H\in\ker\Phi$ and
$|\det(m_H)|=\prod_i|k_i|$, where $m_H$ denotes multiplication by $H$,
then $\ker\Phi=HR$. In particular multiplication by $H$ is rationally
injective.
\end{lemma}
\begin{proof}
The containment $HR\subseteq\ker\Phi$ follows from multiplicativity;
the stated positive integer is the additive index in $R$ of both
subgroups. For $HR$ this is the index--determinant formula for a
nonsingular integral matrix, and for $\ker\Phi$ it is surjectivity.
\end{proof}

Consider the $16/82$ stratum of the height-eight $C_7$ quotient. If its three colour counts at position $j$ are $a_j,b_j,c_j$, write $Z_j=(a_j-c_j)+(b_j-c_j)\omega$ and $U_j=a_j+(a_j+b_j)\omega$. Then $Z_j=(1-\omega)U_j-8(1+\omega)$, so $[Z]=(1-\omega)[U]$ in $R=\mathbb Z[\omega,T]/(1+T+\cdots+T^6)$. For each of the 74 remaining low representatives, the supplement gives residue-field maps of characteristic $q>3$ at which the low has Fourier product 114. At each map, a high $Y$ must therefore vanish or its adjoint must vanish. If conjugation and reversal act on the roots by Frobenius, either choice gives the same zero. Otherwise a global conjugate reversal of the high fixes the choice at the first such map, and both choices are taken at every other one. This gives the 127 orientations. In each, the selected zeros imply $\Phi(U_Y)=0$, since $1-\omega$ is invertible in these fields.

For each characteristic $q$ occurring among the chosen residue fields, evaluate the twelve integral basis elements $T^j,\omega T^j$ ($0\le j<6$) and check the joint matrix of the field maps has full row rank over $\mathbb F_q$. Integer CRT combines the preimages at distinct primes. This joint check matters when two maps lie above the same rational prime. For the signed seed $H$, verify the pooled seven lags and $\lvert\det(m_{U_H})\rvert=\prod_i|k_i|$. Lemma~\ref{lem:residue-index} now puts $[U_Y]$ in $[U_H]R$ and hence $[Z_Y]$ in $[Z_H]R$. Both $[U_H]$ and $1-\omega$ are rationally regular. By Corollary~\ref{cor:seed-fibre} the seven translates of the signed seed exhaust the fibre; conversely each translate satisfies the same evaluations and lags. The translates are distinct because the first-colour total 18 is not divisible by seven.

At energies $16/82$ the index test succeeds on all 127 orientations of the 74 low representatives not already excluded by inert primes. It gives 75 seeds with no negative count and 52 with a negative count. Eight orientations use distinct field maps at the same rational prime. This certificate needs neither a high-word enumeration nor a closest-vector search. The residue-index calculation uses only the given rows, fields and seeds. A second calculation verifies integral divisibility at each affine origin and all twelve grid directions (1,651 identities). A third checks the nearest vectors in each grid, a stronger geometric assertion than lag completeness alone. All three calculations concern the quotient histograms, not their lifts.

\begin{proposition}[The energy $19/79$ quotient stratum]\label{prop:energy-nineteen}
In the normalized height-eight cyclic $C_7$ quotient there are exactly
$4\,860$ ordered centred pairs of energies $(19,79)$ and $238\,140$
with arbitrary independent origins. There are $816$ centred orbits
under common time multiplication and $206$ after also allowing
independent conjugate reversals. These counts concern quotient
histograms, not native length-$56$ lifts.
\end{proposition}
\begin{proof}
Use site colours $(a,b,c)$ with $a+b+c=8$, total inventory $(18,19,19)$
and $Z=\nobreak(a-\nobreak c)+\nobreak(b-\nobreak c)\omega$. The exact low-only inventory recurrence
gives $28\,056$ rows at energy $19$, $4\,008$ when centred, in
$339$ orbits under time units and conjugate reversal. The seven possible
origins are distinct, since the inventory $18$ of the first colour is
nonzero modulo $7$. The pooled lag coefficients are $98$ at zero
and $-16$ elsewhere; their transform at any nonprincipal seventh root
is $114$.

In $137$ low orbits, the complementary Fourier norm is divisible by
an inert prime $p\equiv-1\pmod{21}$ (so $p\equiv2\pmod3$ and
$p\equiv-1\pmod7$, whence complex conjugation fixes every prime ideal
above $p$ in $\mathbb Z[\zeta_{21}]$) but not by $p^2$, at an explicitly
specified character $t$ satisfying $\sum_{j=0}^6 t_j=0$ and
$t_i\overline{t_j}=t_{i-j}$ in $(\mathbb Z/p^2\mathbb Z)[\omega]$.
An Eisenstein norm divisible by $p$ vanishes
modulo $p^2$, since $x^2-xy+y^2=0$ in $\mathbb F_p$ forces
$x=y=0$. The direct residue is checked on each of the $1\,614$
centred lows in these orbits, using one witness prime per orbit
(40 distinct primes in all). This local test can succeed even when
the norm down to $\mathbb Q$ has even $p$-valuation. For example,
the complementary residues $2\,324\bmod 83^2$,
$580\,697\bmod 2\,351^2$, and $1\,066\bmod 41^2$ exclude
three distinct low orbits.

For $200$ further low orbits, the residue-index test
(Lemma~\ref{lem:residue-index}) covers all $337$ branch choices in
finite fields. At each specified spectral zero the high vanishes in
the chosen evaluation or in its reciprocal; a global high adjoint
fixes one orientation, and the other choices are kept. This includes
evaluations in $\mathbb F_{64}=\mathbb F_2[X]/(X^6+X+1)$:
$1-\omega$ remains a unit in characteristic $2$.

The last two orbits require precision $p^2$.
Work in \mbox{$A=(\mathbb Z/p^2)[X]/f(X)$}, where $f$ is monic and
irreducible modulo $p$. If $uv=0$ in $A$, then $u=0$, $v=0$,
or both vanish modulo $p$: an element with nonzero reduction is a
unit, since an inverse modulo $p$ lifts across the square-zero ideal
$pA$. Thus a symmetric complementary zero to precision $p^2$ gives the
three allocations $(2,0),(1,1),(0,2)$ at reciprocal roots. One low orbit
requires three branches at $p=2$ in residue degree six; the other has
six branches from an independent simple and a squared zero at $43$.
The original field relations and all the spectral identities are checked
at their stated precision. No assertion that the two pure choices exhaust
a repeated factor is used.

For each resulting chart, the integral evaluation of the twelve basis
elements is onto the product of the specified additive residue groups.
Indeed, within a rational prime, full joint rank after reduction gives
a minor invertible modulo the largest power of that prime; thus target
coordinates can be lifted simultaneously, including blocks specified
only to smaller precision. Combine distinct primes by coordinatewise CRT.
The oriented kernel therefore has certified index
$\prod_i p_i^{e_i f_i}$ for precision $p_i^{e_i}$ and residue degree
$f_i$. The determinant of multiplication by the normalized signed seed
$U_H$ has exactly this absolute value, and all required images of $U_H$
vanish. Hence the kernel is $(U_H)$. With
$[Z_H]=(1-\omega)[U_H]$, multiplication by $[Z_H]$ is rationally
injective as well. Its seven pooled lags are verified directly.
Any actual companion is now an integral seed multiple in the quotient,
so the normalized seed criterion gives precisely the seed's seven
translates. No affine search or high-row traverse is needed by the
certificate.

Each of the $346$ charts has a signed seed. Of these seeds, $206$ have no negative bin and $140$ have a negative bin
($125$ have minimum bin $-1$, $15$ have $-2$). The indicated symmetries
restore $4\,860$ distinct centred pairs, each checked again at all seven
lags. Under common time multiplication $804$ orbits have size $6$ and
$12$ have size $3$; under the larger action $199$ have size $24$
and seven have size $12$. The two independent origins multiply the
centred count by $49$. The exact calculation reconstructs all the pairs in this energy stratum and their orbits.
\end{proof}

\subsection*{Signed companions at prime widths}
Here the \emph{low} denotes the prescribed histogram and the \emph{high} its unknown companion; their energies are not assumed to be ordered. We allow integer entries of either sign, keeping the prescribed site and colour totals. Even when all entries are nonnegative, a companion on the quotient need not lift to a pair of words at the original length. For seven sites the possible highs correspond to integral elements of a cyclotomic field with a prescribed norm. The norm must be positive at every real embedding and have even valuation at each prime fixed by conjugation. Allocating the valuations at conjugate primes counts the centred companions. Each has seven translates. For positive integers $n$, Schmidt~\mbox{\cite[\S2 and Proposition~3.1]{Schmidt}} studies the ideal equation $A\bar A=(n)$ and the passage from an ideal to a generator of prescribed norm. Here the target lies in the real subfield, and the colour totals impose a residue condition. We prove the required unit-norm and residue statements below.

\begin{theorem}[Local--global signed companions at seven sites]\label{thm:c7-signed-local-global}
Let $h>0$, $h\equiv2\pmod3$, and write
$n=7h$, $r=(n-2)/3$, $s=(n+1)/3$.
A normalized signed histogram has triples of integers
$(a_j,b_j,c_j)$ of sum $h$ at the seven cyclic sites, and total colour
inventory $(r,s,s)$. It is physical as a quotient histogram if all its
counts are nonnegative. Put $E=\mathbb Z[\omega]$,
$\omega^2+\omega+1=0$, $T=\zeta_7$,
$O=E[T]=\mathbb Z[\zeta_{21}]$ and $F=\mathbb Q(\zeta_{21})^+$.
For a given normalized signed low $A$ set
\[
  U_A=\sum_{j=0}^6\big(a_j+(a_j+b_j)\omega\big)T^j,\qquad
  \beta=\frac{2(n+1)}3-U_A\overline{U_A}\in\mathcal O_F.
\]
Then $A$ has a normalized signed companion for the pooled lag target
$2(n+1)\mathbf1_{t=0}-2h$ if and only if $\beta$ is totally positive
and $v_{\mathfrak P}(\beta)$ is even at each prime of $O$ fixed by
conjugation. If these conditions hold, the number of distinct centred
signed companions at this fixed ordered low is
\[
 \prod_{\{\mathfrak P,\bar{\mathfrak P}\},\,\mathfrak P\ne\bar{\mathfrak P}}
    \big(v_{\mathfrak P}(\beta)+1\big).
\]
Each centred high has seven distinct choices of origin;
no independent high adjoint has been folded in this formula. For
$h\ge35$ the same criterion and count apply to \emph{nonnegative}
companion histograms. They do not assert any simultaneous lift to the
underlying native length-$n$ words.
\end{theorem}
\begin{proof}
Write $Z_j=(a_j-c_j)+(b_j-c_j)\omega$. Site by site,
$Z_j=(1-\omega)(a_j+(a_j+b_j)\omega)-h(1+\omega)$.
The nonprincipal Fourier target is therefore exactly
$U_B\overline{U_B}=\beta$ in $O$.
The quotient $O/(1-T)\simeq E/7E$ sends a spectral class to its
augmentation modulo seven. The inventory prescribes the residue $\delta=r+(r+s)\omega\equiv4+2\omega\pmod7$.
Its norm is $5$ modulo seven, so \mbox{$\beta(1)\equiv2/3-5\equiv5\pmod7$} and $\beta\ne0$.

Put $K=\mathbb Q(\zeta_{21})$. A norm $y\bar y=\beta$ is totally positive at all real embeddings and has even valuation at every prime fixed by conjugation. Conversely, under those conditions an integral ideal $I$ may allocate the two exponents above a distinct conjugate pair as $(i,v-i)$, $0\le i\le v$; the exponent at a fixed prime is forced. Thus $I\bar I=(\beta)$. For a principal ideal $I=(y)$ the remaining question is whether $\beta/(y\bar y)$ is the norm of a unit: the generators are exactly $uy$ with $u$ a unit. We prove this unit-norm condition here for the real-subfield target $\beta$.

The fields of conductors 15 and 21 have class number one~\cite[Main Theorem]{Masley}. For conductor 21 the absolute discriminant is
$21^{12}/(3^6 7^2)$. The degree-$12$ Minkowski bound is less than
$113$ (use $\pi>31/10$). If $q\nmid21$ then its residue degree is
$\operatorname{ord}_{21}(q)$; at $3,7$ use the order modulo $7,3$,
respectively. The only prime ideal norms below $113$ are $7,43,64$.
For $X=\zeta_{21}$ the integer absolute norms of
$1-X+X^3$, $1+X-X^3$, and $1-X^3-X^9$ are $7,43,64$, respectively.
These principal ideals are prime by the indicated residue degrees,
and Galois conjugation covers every prime of each type. Minkowski's
bound proves the assertion.

Choose $y$ generating $I$; then $e=\beta/(y\bar y)$ is a totally positive unit of the real subfield $F$. To correct $y$ by a unit it suffices to show every such $e$ is a unit norm, as also established in \cite[Corollary~6.14~and~Table~1]{BP}. By Dirichlet's theorem the units of $F$ modulo squares form a six-dimensional space over $\mathbb F_2$. For $z=\zeta_{21}$, the real units $z^{(1-a)/2}(1-z^a)/(1-z)$ have signs given by $\sin(\pi ab/21)/{\sin(\pi b/21)}$ at $b=1,2,4,5,8,10$. Their five rows of negative-sign bits for $a=5,11,13,17,23$ are
\[
 000110,\quad010001,\quad010100,\quad011000,\quad100100 .
\]
They are independent: columns $1,4,10,8$ (labelled by $b$) first isolate the last, fourth, second and first rows. Thus the totally positive units have at most two classes modulo squares. The unit $v=1-z$ has totally positive norm $v\bar v$ which is not a real unit square: otherwise $v/w$ for a real unit $w$ would be an integral unit of absolute value one at all embeddings, hence a root of unity. Its conjugate divided by itself, $-z^{-1}$, has order 42 and is not a square in the root group $\mu_{42}$ of $K$, although such a ratio for a root of unity is a square. This proves that every totally positive unit is a square or a square times $v\bar v$, hence is a unit norm. Correct $y$ using that norm. Conversely two norm-$\beta$ generators of the same ideal differ by an integral unit of modulus one at all embeddings, hence by a root of unity. Here $\mu_{42}=\mu_6\mu_7$.

The prescribed residue causes no loss. Modulo seven, evaluation at
$\omega=2,4$ gives $E/7E\cong\mathbb F_7^2$, exchanging factors under
conjugation. In these coordinates $\delta=(1,5)$. Every $y$ above has
residue of norm $5$ and hence differs from $\delta$ by a norm-one
unit. This group has order six, and the six Eisenstein roots of unity
map onto it bijectively. There is a unique such phase taking the
residue of $y$ to $\delta$. Any seven-coefficient representative now
has the prescribed augmentation after adding the unique common
coefficient $(r+(r+s)\omega-\sum_j u_j)/7\in E$ to all sites.
Writing the resulting coefficient as $x_j+y_j\omega$ recovers the
signed triples $(x_j,y_j-x_j,h-y_j)$. The sum of each $Z$-word is
$-1$. Thus the pooled nonprincipal equality lifts to the full lag
equation: the difference from $2(n+1)$ times the identity is constant,
and its augmentation is $2-2(n+1)=-2n$. The remaining roots of unity
$T^j$ simply translate the high. As $r\equiv4\pmod7$, each translation
class has exactly one centred high. This proves both directions and
the exact product formula.

Finally, for any colour entry $a$ put $l=3a-h$. At a site with other
entries $b,c$ we have \mbox{$4N(Z)=l^2+3(b-c)^2$}. The sum of the seven
$l$'s in that colour is $-2$ or $1$. A negative entry has
$l\le-h-3$, so the other six contrasts sum to at least $h+1$.
Cauchy--Schwarz gives $24E_B\ge6(h+3)^2+(h+1)^2$.
The zero lag gives $E_A+E_B=12h+2$; each site has norm at least one
because $h\not\equiv0\pmod3$, so $E_B\le12h-5$. The difference of the
two bounds is $(h-35)(7h-5)$. At $h=35$ equality would force the other
six contrasts to equal $6$, but each is $-h\equiv1\pmod3$.
Thus no bin can be negative for the stated heights. The supplement gives the arithmetic checks. Corollary~\ref{cor:c7-sharp-capacity} treats height $32$.
\end{proof}

\begin{corollary}[The sharp seven-site capacity threshold]\label{cor:c7-sharp-capacity}
Every normalized signed seven-site pair of admissible height $h\ge32$ consists of nonnegative histograms. The preceding admissible height, $29$, admits a physical low and a signed companion with a negative bin. Thus $32$ is the least admissible eventual threshold.
\end{corollary}
\begin{proof}
Only $h=32$ remains. The normalized inventory is $(74,75,75)$, the pooled energy is $386$, and each shore costs at least seven since $h\not\equiv0\pmod3$. If a colour count $a$ is at most $-2$, its contrast $l=3a-32$ is at most $-38$. The six other contrasts of that colour sum to at least $36$. The site identity above would give a shore energy of at least $(38^2+36^2/6)/4=415$, impossible. A negative bin must therefore be $-1$, and its site costs at least $\lceil35^2/4\rceil=307$. Two negative sites would cost at least $614$; two negative bins at one site would give $(-1,-1,34)$ up to colours, of norm $1225$. Thus there is exactly one negative bin; translate its site to zero. The other six sites are nonnegative and together cost at most $379-307=72$.

There are 84 nonnegative triples of height 32 and norm at most 72. For each choice of the negative colour at zero, the other two counts there sum to 33. Select six of the 84 triples, with repetitions allowed, whose colour totals complete the inventory and whose energies fit the remaining budget. Place them at the six nonzero sites in every distinct order. This gives 14 possible triples at zero, 848 multisets with the triple at zero fixed, and $196{,}256$ ordered rows.

Both rows share a single energy budget at each nonzero shift. For a row with contrasts $z_j$, put
\[ E_k(z)=\sum_{j\in C_7}\bigl|z_j+(1+\omega)z_{j+k}+\omega z_{j+2k}\bigr|^2,\qquad k=1,\ldots,6. \]
If $P_z(t)=x_t+y_t\omega$, expansion gives $E_k(z)=3x_0+2(x_k+y_k)+2y_{2k}-x_{2k}$: the two adjacent cross terms have coefficient $-\omega$ and the outer one has coefficient $\omega^2$.
The pooled lag is $386$ at zero and $-64$ elsewhere. Substitution gives $E_k(A)+E_k(B)=3\cdot386+2(-64)-(-64)=1094$ for every signed pair. Thus neither row can exceed $1094$ at any shift.
Every one of the $196{,}256$ candidates exceeds that bound; the smallest value of $\max_k E_k(B)$ is $1096$. In order $k=1,\ldots,6$, the first excess occurs for $84{,}238$, $42{,}244$, $45{,}904$, $12{,}038$, $10{,}332$ and $1{,}500$ candidates, respectively. Hence no candidate has a mate.
The supplement also excludes these rows using the second and third elementary symmetric functions of the six nonprincipal Fourier powers.

At $h=29$ take the rows below, according as a site is zero, a nonzero quadratic residue $R$ or a nonresidue $N$ modulo seven:
\[
\begin{array}{lccc}
&0&R&N\\
 A&(10,8,11)&(11,9,9)&(8,11,10)\\
 B&(16,-1,14)&(8,12,9)&(9,11,9).
\end{array}
\]
Each has inventory $(67,68,68)$; their pooled lags are $350$ at zero and $-58$ at all six other sites. This proves sharpness for signed quotient histograms, not an obstruction to a native pair.
\end{proof}

\begin{theorem}[Five-site companions and a sharp capacity threshold]\label{thm:c5-signed-local-global}
The criterion and exact centred count of Theorem~\ref{thm:c7-signed-local-global}
also hold on $C_5$, now with $h\equiv1\pmod3$, $n=5h$,
$s=(n+1)/3$, $r=s-1$, $T=\zeta_5$, $K=\mathbb Q(\zeta_{15})$ and
$\beta=2s-U_A\bar U_A$. Each centred companion has five distinct
translates. Every normalized signed companion is
nonnegative for $h\ge22$. This uniform eventual threshold is sharp
among admissible heights.
\end{theorem}
\begin{proof}
The absolute discriminant is $1{,}265{,}625$ and the Minkowski bound is below eight.
For $2,3,5,7$ the residue degrees are $4,4,2,4$, so no prime ideal of
norm at most seven exists. The class number is therefore one, and the real
unit-square quotient has dimension four. The positive-unit norm
property also follows from \cite[Corollary~6.14 and Table~1]{BP}.
With the units and sine
sign formula used at seven sites, take $z=\zeta_{15}$ and embeddings
$b=1,2,4,7$. For $a=7,11,17$ the three independent sign vectors
are $0011,0101,1001$. Again $v=1-z$ is a unit and $v\bar v$ is not
a real-unit square, now because $-z^{-1}$ is not a square in
$\mu_{30}$. The preceding argument therefore adjusts every admissible
ideal generator to norm $\beta$. Conversely any two such generators
of the same ideal differ by a root in $\mu_{30}=\mu_6\mu_5$.

At $T=1$ the required residue in $E/5E=\mathbb F_{25}$ is
$r+(r+s)\omega\equiv1+3\omega$, of norm two, and $\beta$ reduces
to $2s-2\equiv2$. The norm-one subgroup of the residue field has
order six and is the image of $\mu_6$. Exactly one sixth-root phase
therefore allows the common-coefficient inventory correction. The
five remaining translates have one centred representative since
$r\equiv1\pmod5$. This gives the same product over distinct conjugate
prime pairs as at seven.

In fact a capacity estimate works for any quotient of $m>1$ sites
of common height $h$, with $mh\equiv-1\pmod3$, the same normalized
inventories and the same pooled target. A negative bin gives, by
the site identity and Cauchy--Schwarz used above,
\[
 (m-1)(h+3)^2+(h+1)^2\le4(m-1)E_B
 \le4(m-1)\big(2(m-1)h+2-m\big).
\]
For the upper bound the other row costs at least one per site.
At $m=5$ the left minus the right is $5h^2-102h+85$, positive
for $h\ge22$. At $h=19$ the actual signed rows
\[
\begin{split}
 A&=((7,6,6),(6,7,6),(6,6,7),(6,6,7),(6,7,6)),\\
 B&=((-1,10,10),(8,6,5),(8,5,6),(8,5,6),(8,6,5))
\end{split}
\]
have inventories $(31,32,32)$ and pooled lags $(154,-38,-38,-38,-38)$.
The low is physical and this signed high has a negative count. This
proves sharpness without asserting anything about existence of
native pairs of length 95. The supplement gives exact arithmetic checks of this $h=19$ sharpness pair and an $h=22$ nonnegative witness.
\end{proof}

\subsection*{The count at every prime width}
At widths five and seven, once the positivity and parity tests pass, each way of allocating the conjugate prime factors gives one companion up to translation. At a general prime width that count can be too large. Besides its norm, a generator must have the residue prescribed by the colour totals: reduce modulo the width and set the time root equal to one. Theorem~\ref{thm:prime-ray-count} tests which ideals have a generator with both properties, and Proposition~\ref{prop:ray-splitting} identifies the part of the obstruction that comes from residues. In the eleven-site example that follows, just one of three allocations passes.
\begin{theorem}[Signed companions at every prime quotient width]\label{thm:prime-ray-count}
Let $q>3$ be prime, $h>0$, \mbox{$qh\equiv2\pmod3$},
$s=(qh+1)/3$ and $r=s-1$.

Fix a signed integral low histogram
$A=((a_j,b_j,c_j))_{j\in C_q}$ with site height $h$ and inventory
$(r,s,s)$. Write $\omega=\zeta_3$, $T=\zeta_q$,
$K=\mathbb Q(\omega,T)$, $F=K^+$ and $E=\mathbb Z[\omega]$.
Use $x^*=\bar x$ for complex conjugation. Define
\[
 U_A=\sum_j(a_j+(a_j+b_j)\omega)T^j,\qquad
 \beta=2s-U_AU_A^*,\qquad \mathfrak f=(1-T)\mathcal O_K,\quad
 \mathfrak f_+=\mathfrak f\cap\mathcal O_F .
\]
All ray class groups below use the indicated \emph{finite squarefree}
modulus, with no real places or positivity condition on principal ideals.
Let $j$ be extension of ideals and set
\[
 D_q=\operatorname{Cl}_{\mathfrak f}(K)/
          j\operatorname{Cl}_{\mathfrak f_+}(F).
\]
If $\beta$ is not totally positive, or some prime of $K$ fixed by $*$
has odd valuation in $\beta$, there are no signed companions. Otherwise
there exists $x\in K^\times$ with $xx^*=\beta$, a unit at every prime
above $q$, reducing to $\delta=-(2+\omega)/3$ in the product of the residue fields
at $\mathfrak f$.

For each integral ideal $I$ with $II^*=(\beta)$, choose a fractional
ideal $S$ prime to $\mathfrak f$ satisfying $S/S^*=I/(x)$.
The image $[S]\in D_q$ is independent of the choices of $x,S$.
The number of centred normalized signed mates to this fixed ordered
low is exactly the number of such $I$ with $[S]=1$. Each gives $q$
distinct origins. No high adjoint is identified. Equivalently, orient
each pair of distinct conjugate primes $P,P^*$ of exponent
$e_P=v_P(\beta)>0$. Take $I_0$ with exponent zero at $P$ and $e_P$
at $P^*$ (half the exponent at each fixed prime). Then the count is
the coefficient of the identity in
\[
 [S_0]\prod_{\{P,P^*\}}(1+[P]+\cdots+[P]^{e_P})
       \quad\text{in }\mathbb Z[D_q].
\]
Here $[S_0]$ is evaluated at $I_0$ and $[P]$ is the image of the
ordinary ideal $P$ in the indicated ray class group quotient.
\end{theorem}
\begin{proof}
One has $\mathcal O_K=E[T]\simeq E[X]/\Phi_q(X)$,
$\mathcal O_K/\mathfrak f\simeq E/qE$ by $T\mapsto1$.
The modulus is the product, to exponent one, of the primes above $q$:
$q$ is unramified in $E$ and totally ramified over $E$ in adjoining $T$.
The quadratic extension $K/F$ is unramified at all finite primes.
Indeed only $3,q$ can ramify in $K/\mathbb Q$, and their inertia
fixes $T,\omega$ respectively, excluding $*$ in either case.
In particular $\mathfrak f_+\mathcal O_K=\mathfrak f$.

The literal required augmentation is $\Delta=r+(r+s)\omega$.
Its residue $\delta$ above has norm $1/3$; $\beta$~also has residue
$2/3-1/3=1/3$, so is nonzero and a unit over $q$. The cyclic Hasse norm theorem \mbox{\cite[Theorem VIII.3.1]{Milne}} gives a fractional norm solution exactly under the
stated conditions: at real places $K/F$ is complex and requires
positivity; at split finite places the local norm is surjective;
at inert finite places unit norms are surjective and valuations
must be even. This includes the primes at $3,q$, with no finite
ramification or additional local condition at the modulus.

Above $q$ a fractional solution $x$ has valuation zero at fixed primes
and opposite valuations at split pairs. By weak approximation take
$b$ with $v_P(b)=-v_P(x)$ and $v_{P^*}(b)=0$ on each split pair there.
Replacing $x$ by $xb/b^*$ makes it a unit above $q$.
Now $t=\delta/(x\bmod\mathfrak f)$ has norm one in $E/qE$.
Every norm-one residue $t$ has the form $v/v^*$: take $v=1+t$ unless
$t=-1$, and then take $v=\omega-\omega^2$. These formulas work in
the split product as well as the field. Lift $v$ to $E$ and multiply $x$ by $v/v^*$
to obtain the required residue.

The ideal $I/(x)$ has opposite valuations at conjugate primes and zero
at fixed primes and over $q$; choosing one prime of each pair supplies
$S$. Two choices of $S$ differ by a $*$-invariant ideal. Every such
ideal prime to $\mathfrak f$ is extended from $F$: at split primes
its two exponents are equal, and at inert primes the ramification
index is one. If $x'$ is a second normalized solution, $z=x'/x$ has
$zz^*=1$ and $z\equiv1\pmod{\mathfrak f}$. Since the residue
characteristic is odd, $t=(1+z)/2$ is nonzero, $t\equiv1$, and
$z=t/t^*$. Replacing $S$ by $S/(t)$ gives the same ray class.

If $[S]=1$, one has $S=j(J)(t)$ with $J$ prime to $\mathfrak f_+$
and $t\equiv1\pmod{\mathfrak f}$. Hence $y=xt/t^*$ generates $I$,
is integral, has norm $\beta$ and residue $\delta$. Conversely, for such
a $y$ generating $I$, apply the same $(1+z)/2$ identity to $z=y/x$;
then $S$ differs from $(t)$ by an extended ideal, and $[S]=1$.
Moving one exponent from $P^*$ to $P$ multiplies $I/(x)$ by $P/P^*$
so we may replace $S$ by $PS$. Its class is multiplied by $[P]$,
which proves the coefficient formula.

Represent any successful $y$ by $q$ coefficients $u_j\in E$.
Presentations differ by adding a common coefficient. Precisely one
has augmentation $\Delta$, obtained by adding
$(\Delta-\sum_j u_j)/q$ at every site. At $u_j=v+w\omega$ recover
$(v,w-v,h-w)$; this gives the required inventory. In the cyclic
group ring the contrast $Z=(a-c)+(b-c)\omega$ equals
$(1-\omega)U-h(1+\omega)$ at each site. The pooled contrast product
is therefore $2(qh+1)$ modulo the all-ones word; since both contrast
augmentations are $-1$, its coefficient at lag $t$ is exactly
$2(qh+1)\mathbf1_{t=0}-2h$. Conversely these lag equations imply the
spectral norm condition. Two generators of the same ideal with the
same norm differ by a unit of conjugate norm one; all its archimedean
absolute values are one, so Kronecker gives a root of unity.
Here these are $\mu_{6q}=\mu_6\mu_q$; reduction maps $\mu_6$
injectively and kills $\mu_q$. The common unit residue $\delta$
therefore leaves precisely the $q$ time translates. Each orbit has
one centred member, e.g. $\sum j a_j=0\pmod q$: replacing $a_j$
by $a_{j-t}$ adds exactly $tr$ to the moment, and $r\equiv-2/3\ne0$.
\end{proof}

At height one and prime length $q>3$, $q\equiv2\pmod3$, Theorem~\ref{thm:prime-ray-count} counts the centred normalized mates of a given ternary word with the prescribed inventory.
Each coefficient of the high contrast $Z_B$ is $1$ modulo $1-\omega$, so Theorem~\ref{thm:factor-reconstruction} makes $Z_B$ ternary.
The height fixes the triple for each coefficient. Allowing all origins multiplies the count by $q$.

\begin{proposition}[What the ray obstruction measures]\label{prop:ray-splitting}
Put $H_q=\{u\in(E/qE)^\times: uu^*=1\}$. There is an exact sequence
of finite abelian groups
\[
 1\longrightarrow H_q/\mu_6\longrightarrow D_q\longrightarrow
 \operatorname{Cl}(K)/j\operatorname{Cl}(F)\longrightarrow1,
 \qquad |H_q|=q-\left(\frac{-3}{q}\right).
\]
\end{proposition}
\begin{proof}
Forget the modulus; each ordinary ideal class has a representative
coprime to $\mathfrak f$ (likewise over $F$), so the last map is onto.
Its kernel is represented by principal ideals $(u)$ with $u$ a local
unit over $q$, after dividing by an extended ideal from $F$.
Their class is determined by the angular residue
$(u/u^*)\bmod\mathfrak f$: equal angular residues give a quotient
with fixed residue in $\mathbb F_q^\times$, which lifts to a rational
integer prime to $q$; divide by that integer to obtain a ray-trivial
generator. Every angle occurs by the residue construction above.

If $(u)$ is trivial in $D_q$, write $(u)=j(J)(t)$ with $t\equiv1$.
The ideal of $u/t$ is fixed, so $(u/t)/(u/t)^*$ is an integral unit
of conjugate norm one, in $\mu_{6q}$. Its residue lies in $\mu_6$.
This includes possible capitulation of $F$-ideals: mere invariance
of the ideal, not a principal generator over $F$, suffices.
Conversely $v=1-\omega T$ is an integral unit since
$\Phi_{3q}(1)=1$, and $v/v^*=-\omega T$ reduces to $-\omega$, a
generator of $\mu_6$. Thus exactly those six angular residues die.
Finally $E/qE$ is either $\mathbb F_{q^2}$ or
$\mathbb F_q\times\mathbb F_q$ with the usual conjugation; the
norm-one groups have orders $q+1$ and $q-1$ respectively.
\end{proof}

The count also applies to nonnegative histograms at sufficiently large heights. For $q\ge11$ it suffices that $h\ge8q-21$: in the capacity inequality above the left side minus the right side is
\[
 qh^2-(8q^2-22q+12)h+4q^2-3q.
\]
At $h=8q-21$ this is $12(q-7)(q-3)>0$, and it increases thereafter. This is a sufficient bound, not claimed sharp. No quotient count here gives a simultaneous native lift.

For an example with three allocations and one centred mate, take $q=11,h=79$ and the positive low with $(19,50,10)$ at zero
and $(27,24,28)$ at each other site. Its inventory is $(289,290,290)$;
the $U$-coefficient at zero minus the common $U$-coefficient at the
other sites is $-8+18\omega$. This is the value at every nonprincipal
character and has norm $532$. Hence $\beta=2\cdot290-532=48$. Every generator $y$
with $yy^*=48$ is divisible by $4$: conjugation is Frobenius to
the fifth power at $2$ since $2^5\equiv-1\pmod{33}$. The ring
$\mathcal O_K/2$ is reduced, so reduction followed by division by
two may be applied twice. The remaining norm is three.

At three there are exactly two distinct conjugate primes in
$K=\mathbb Q(\zeta_{33})$, each with ramification index two and
residue degree five: $3$ has order five modulo eleven, and $-1$ does
not belong to this order-five group. Thus $(3)=P^2(P^*)^2$. The three
integral allocations of norm three are represented by
$D$, $1-\omega$ and $D^*$, where
$D=\sum_{j\in\{1,3,4,5,9\}}T^j$. Directly $D+D^*=-1$ and
$DD^*=3$ (each nonzero difference occurs twice), so the outer ideals
are coprime; $(1-\omega)^2$ differs from $(3)$ by a unit,
giving the middle allocation. Label $P=(1-\omega,D)$ and
$P^*=(1-\omega,D^*)$. The valuation pairs at $(P,P^*)$ are
$(2,0),(1,1),(0,2)$ respectively. All other generators in one
allocation with the same norm differ by a root of unity.

Modulo $T-1$, both $4D$ and $4D^*$ reduce to $9$ modulo eleven
and therefore miss the required $3+7\omega$ even after a sixth-root
phase. In contrast $-4(1+\omega)(1-\omega)=-8-4\omega$
has precisely that residue. There is exactly one centred mate:
$(19,30,30)$ at zero and $(27,26,26)$ elsewhere. This exhibits the
ray test accepting one of three integral spectral allocations. It
counts eleven possible origins, with no native lifting assertion.
The finite calculation checks the three allocations, all eleven actual lags, and the eleven origins. It does not compute arbitrary ray class groups.

\subsection*{Where an integral norm ceases to suffice}
Proposition~\ref{prop:eleven-residue} gives a single low whose complementary norm has an integral solution but whose inventory prevents every signed companion.
\begin{proposition}[The norm test fails at eleven sites]\label{prop:eleven-residue}
On $C_{11}$ at height $h=73$ take the nonnegative low histogram
$(17,48,8)$ at zero and $(25,22,26)$ at the other ten sites.
Its complementary target is $\beta=4$. This is the norm of the
integer $2$, but the low has no signed companion of the prescribed
inventory. In particular total positivity and even valuations at
the self-conjugate primes, sufficient on $C_5$ and $C_7$, do not
suffice here.
\end{proposition}
\begin{proof}
Write $E=\mathbb Z[\omega]$, $\omega^2+\omega+1=0$,
$R=E[T]/(1+\cdots+T^{10})$ and $*$ for conjugation on $E$ and
$T\mapsto T^{-1}$. At a site put $U=a+(a+b)\omega$. The totals
are $(r,s,s)=(267,268,268)$, so the required augmentation is
$\delta=r+(r+s)\omega\equiv3+7\omega\pmod{11}$.
The spectral value $U_A$ in $R$ is just the difference of
exceptional and ordinary coefficients, $-8+18\omega$, of norm $532$.
Since $Z=(a-c)+(b-c)\omega=(1-\omega)U-h(1+\omega)$,
the pooled nonprincipal lag equations require any mate to satisfy
$U_BU_B^*=2s-532=4$.

The ring $R/2R$ is reduced: it is a quotient of $\mathbb F_4[T]$
by the squarefree factor $1+\cdots+T^{10}$ of $T^{11}-1$.
Since $2^5\equiv-1\pmod{33}$, Frobenius to the fifth power is $*$.
Therefore $yy^*=4$ gives $y^{33}=0\pmod{2}$ and $y=2w$ in $R$,
where $ww^*=1$ by torsion-freeness. Identify $R$ with
$E[C_{11}]/E\sum_jT^j$. Lemma~\ref{lem:quotient-unit-rigidity} now
gives $w=\eta T^j$ with $\eta\in\mu_6=\{\pm1,\pm\omega,\pm(1+\omega)\}$.

Evaluation at $T=1$ is well-defined modulo eleven. Consequently the only
possible augmentations of $y$ there are
$\{\pm(2,0),\ \pm(0,2),\ \pm(2,2)\}$ in the basis $(1,\omega)$;
the two signs inside the last pair change together.
None equals $(3,7)$ although its norm is $4$ modulo eleven.
The obstruction is to an inventory-normalized signed quotient mate;
there is no assertion about all native length-$803$ pairs.
\end{proof}

\begin{theorem}[The two prime widths with no inventory obstruction]\label{thm:prime-width-dichotomy}
Among prime cyclic widths $q>3$, five and seven are exactly those at
which an integral solution of $yy^*=\beta$ suffices for a signed
companion at every admissible height and every normalized low.
At each prime $q\ge11$ there are strictly positive normalized lows at
arbitrarily large admissible heights of \emph{both} parities for
which $\beta$ is an actual integral norm but no signed companion
exists. For $q\ge17$ the value of $\beta$ in such examples may be any
one of infinitely many rational primes.
\end{theorem}
\begin{proof}
Write $k_0=\mathbb Q(\omega)$, $K=k_0(T)$ for $T=\zeta_q$,
$E=\mathbb Z[\omega]$, $\mathcal O=E[T]$, and $S=E/qE$. Evaluation
at $T=1$ maps $\mathcal O$ onto $S$ and respects conjugation $*$.
Write $s=(qh+1)/3$, $r=s-1$. The necessary normalized residue and
its norm are
\[
 \delta=r+(r+s)\omega=-(2+\omega)/3\pmod q,\qquad
 \delta\delta^*=1/3,\qquad \delta/\delta^*=1+\omega .
\]
The last element has order six. Conversely an integral solution
with residue $\delta$ gives the signed histogram by the uniform
coefficient correction used above. The norm-one group $H$ of $S$
is cyclic of order $N=q-\big(\frac{-3}{q}\big)$: the residue algebra
is $\mathbb F_{q^2}$ or $\mathbb F_q\times\mathbb F_q$. The
roots of unity of $K$ are $\mu_{6q}$ and reduce exactly to
$\mu_6$. In particular multiplying a norm generator by a root
changes the residue of $y/y^*$ only by $\mu_3$.

\proofstep{Construct a prime norm with no permitted phase}
Let $q\ge17$, $m=\operatorname{ord}_q(3)$ and $d=(q-1)/m$.
The only prime divisors of $3^i-1$, $1\le i\le6$, are
$2,5,7,11,13$. Thus $m>6$ and $d<N/6$. Put $b=1/3\in\mathbb F_q$.
We need an $a\in S^\times$ with $(aa^*)^d=b$ for which
$w=a/a^*$ generates $H$. In the inert case use a generator $z$ of
$\mathbb F_{q^2}^\times$; $g=zz^*$ and $z/z^*$ generate
$\mathbb F_q^\times$ and $H$. Write $b=g^{dt}$,
$\gcd(t,m)=1$, and choose \mbox{$j\equiv t\pmod m$} and \mbox{$j\equiv1\pmod N$}.
This is compatible since $\gcd(m,q+1)\mid2$ and $t$ is odd if $m$
is even. Then $a=z^j$ works. In the split case take a generator
$g$ of $\mathbb F_q^\times$ and $a=(g^{u+1},g^u)$; the same
conditions reduce to $2u+1\equiv t\pmod m$, which is solvable.

Let $\sigma_b$ fix $k_0$ and send $T$ to $T^b$, and let
$L=K^{\langle\sigma_b\rangle}$. This abelian extension of
$\mathbb Q$ contains $k_0$ and $[L:k_0]=d$. Reduction
$\mathcal O_L\to S$ is onto because it contains the reductions
of $E$; let $J$ be its kernel. Lift $a$ to $a_0\in E$.
The ray class of the ideal $(a_0)$ modulo $J$ contains prime
ideals of positive Dirichlet density~\cite[Theorem VIII.7.2]{Milne}.
Infinitely many have absolute residue degree one: the sum of
$({\rm N}\mathfrak p)^{-s'}$ over primes of larger degree stays
bounded as $s'\downarrow1$, by $[L:\mathbb Q]\sum_\ell\ell^{-2s'}$.
Omit the primes over $2,3,q$. Equality of ray classes yields a
generator $\alpha\in\mathcal O_L$ of each selected prime with
$\alpha\equiv a\pmod J$. Since $L$ is totally imaginary, its field
norm is the positive underlying rational prime $\ell$. This prime
splits completely in the Galois field $L$. Of the $2d$ conjugates
of $\alpha$, exactly $d$ reduce to $a$ and $d$ to $a^*$, because
automorphisms fixing $k_0$ change only $T$, which reduces to one.
Consequently \mbox{$\ell\equiv(aa^*)^d=b\pmod q$}, and
$\ell\equiv1\pmod3$ since it splits in $k_0$. Its Frobenius in
$K/\mathbb Q$ is $\sigma_b$ of order $m=[K:L]$. The $2d$
distinct conjugate prime ideals above $\ell$ in $L$ thus remain
prime in $K$, with the same principal generators.

In any integral factorization $yy^*=\ell$, $(y)$ takes exactly
one prime from each conjugate pair and no other primes. Conversely,
the product of the corresponding $d$ conjugates of $\alpha$ is an
actual generator with precisely that norm: multiplying by its
conjugate gives all $2d$ factors of the full norm. All other
generators of the same ideal with this norm differ by a root of
unity. If $j$ of the selected generators reduce to $a$, it follows
that $y/y^*$ reduces into $\mu_3 w^{2j-d}$, $0\le j\le d$.
To meet the inventory, $w^{2j-d}$ would have to belong to
$\mu_6\setminus\mu_3$. Exponent zero cannot work; a nonzero
exponent of magnitude at most $d<N/6$ cannot put a generator of
$H$ into $\mu_6$. This excludes \emph{every} permissible integral
generator, not just the initial factorization.

\proofstep{Treat the two smaller primes}
For $q=11$ take $M=101$, and for $q=13$ take $M=23$. In either
case $M^2\equiv1/3\pmod q$ and an odd power of $M$ is $-1$
modulo $3q$ (powers five and three, respectively). Thus conjugation
on the reduced ring $\mathcal O/M\mathcal O$ is a power of
Frobenius and $yy^*=M^2$ forces $y=Mv$ with $vv^*=1$.
The latter is a root of unity. But $(\delta/M)^2=1+\omega$
has order six; it is not a square in $\mu_6$. This mechanism
works more generally whenever $\operatorname{ord}_q(3)$ is odd:
$1/3$ has a square root of odd order; its negative has order twice
an odd number and that odd power is $-1$. Choose $M$ in this
residue class modulo $q$ and $-1$ modulo three by Dirichlet's
theorem. In particular this gives an elementary alternative for
all $q\equiv11\pmod{12}$.

\proofstep{Realize the norm by a positive low}
It remains to realize the obstructed norm as the complementary target of a histogram with the prescribed colour totals. We choose a row whose value is constant away from the origin. Its nonprincipal Fourier coefficients are then all equal.
Write $B_0=\ell$ in the first construction and $B_0=M^2$ in the
second. Choose $x=x_0+x_1\omega\equiv\delta\pmod{qE}$ and force
$(x_0,x_1)\equiv(1,0)$ or $(1,2)\pmod4$. Increase $x_0$ by
multiples of $4q$ with $x_1$ fixed. Then
$s=(B_0+N(x))/2$ and $h=(3s-1)/q$ are integers; the two choices
give opposite parities for $s$ and hence for $h$. At $q-1$ sites
take the coefficient $u=[(s-1)+(2s-1)\omega-x]/q$, and take
$u+x$ at the origin. These integral coefficients recover the
required inventories, and each bin is $h/3+O_q(1+|x_0|)$. Since
$h$ grows quadratically, all bins are eventually strictly positive.
The low spectrum is $x$ and its complementary target is $B_0$.
Theorems~\ref{thm:c7-signed-local-global} and~\ref{thm:c5-signed-local-global}
supply the two positive widths.
\end{proof}

Here is a numerical example of the prime-norm argument, which
does not use a density computation. For $q=17$,
$\alpha=-9+7\omega$ has prime norm $193\equiv1/3\pmod{17}$,
and $\alpha/\bar\alpha=11+2\omega\pmod{17}$ has order 18.
The two primes generated by $\alpha,\bar\alpha$ stay prime in
$K$ since $\operatorname{ord}_{17}(193)=16$.
At $h=49$ the low is $(37,6,6)$ once and $(15,17,17)$ sixteen
times; at $h=52$ it is $(6,7,39)$ once and $(18,18,16)$ sixteen
times. Both have actual complement 193 and neither has a normalized
signed mate. The supplement verifies both examples using integer arithmetic. These failures
concern particular quotient lows, not the existence of unrelated
native pairs.

The obstruction persists when every bin of the prescribed histogram is positive. It can also distinguish two rows of the same height that agree on all counts of their third colour.
\begin{corollary}[Two nearby lows at the same height]\label{cor:nearby-lows}
Fix a prime $q\ge11$. At arbitrarily large admissible heights of each parity, two strictly positive normalized lows can have the same third-colour histogram site by site, while one has no signed companion and the other has a strictly positive companion. Away from the origin, the second low moves just one count per site from the first colour to the second. At the origin it reverses these moves, so the total $\ell^1$ distance is $4(q-1)$, independent of height.
\end{corollary}
\begin{proof}
Fix one odd positive integer $B$ from Theorem~\ref{thm:prime-width-dichotomy}: $B\equiv1/3\pmod q$ is a norm with no generator of residue $\delta$. Take a lift $d\in E$ of $\delta$. Choose $u=d+qv$ with odd norm and
\[
 L=(B-N(u)-q^2)/q\equiv\operatorname{Tr}(d)\pmod q .
\]
Changing $v$ changes $N(d+qv)$ modulo $q^2$ by $q\operatorname{Tr}(\bar d v)$. The trace modulo $q$ is onto since $q$ is odd, and $d$ is a unit modulo $q$. Independently require $u\ne0$ in $E/2E=\mathbb F_4$. This gives the two conditions by the Chinese remainder theorem. Now $L$ is odd. Since $\operatorname{Tr}(a+b\omega)=2a-b$ is onto $\mathbb Z$, choose $x\equiv d\pmod{qE}$ with trace $L$ and vary $x$ by $qt(1+2\omega)$, $t\in\mathbb Z$. Write $x=(L+j\sqrt{-3})/2$. The odd integer $j$ advances by $2q$, so its square takes both values 1 and 9 modulo 16 infinitely often. Thus $N(x)=(L^2+3j^2)/4$ takes both odd classes modulo four. Consequently $s=(N(x)+B)/2$ and $h=(3s-1)/q$ are integers and $h$ takes both parities at arbitrarily large sizes.

By construction $N(x+q)+N(u)=N(x)+B=2s$. For each $v'=x,x+q,u$, put $(\Delta-v')/q$ at every site and add $v'$ at zero; here $\Delta=(s-1)+(2s-1)\omega$. This gives the required inventory and constant value $v'$ at every nonprincipal Fourier character. For fixed $q,B$ the recovered bins are $h/3+O_{q,B}(1+|t|)$, so all are strictly positive for large $|t|$. The pulse $x$ has complementary target $B$ and no signed mate. The other two pulses have pooled power $2s$ at every nonprincipal character and the prescribed augmentation, so they satisfy every quotient lag. Replacing $x$~by $x+q$ subtracts 1 from each nonorigin coefficient and adds $q-1$ at zero. In the conversion $a+b\omega\mapsto(a,b-a,h-b)$ this changes only the first two colours, as stated.
\end{proof}
For $q=17$, $B=193$, the construction in Corollary~\ref{cor:nearby-lows} gives examples at $h=7420$ and $7447$. The supplement gives the three histograms at each height and checks all seventeen pooled lags of the successful pair.

\subsection*{Gluing the character components}
At prime cyclic width the nonprincipal characters form one Galois orbit. On a finite abelian group there can be several. A tuple of norm solutions gives an integral histogram exactly when the group order divides every Fourier inversion numerator in the Eisenstein integers. To count each companion once, centre the second colour. Its total is coprime to the group order.
\begin{theorem}[Signed companions on finite abelian quotients]\label{thm:abelian-fourier-glue}
Let $G$ be finite abelian of order $m$, let $h>0$ with $mh\equiv2\pmod3$,
and put $s=(mh+1)/3$, $r=s-1$, $E=\mathbb Z[\omega]$, $\omega=\zeta_3$.
A normalized signed histogram has integral triples of sum $h$ per site
and colour totals $(r,s,s)$. Fix such a low $A$ and put
$U_A(g)=a_g+(a_g+b_g)\omega$, $\Delta=r+(r+s)\omega$.
Choose one $\chi$ per nonprincipal orbit of characters of $G$ under
Galois automorphisms fixing $\mathbb Q(\omega)$. If $\chi$ has
order $d$, put $K_\chi=\mathbb Q(\omega,\zeta_d)$,
$\widehat U_A(\chi)=\sum_g U_A(g)\chi(g)$ and
\[
 \beta_\chi=2s-\widehat U_A(\chi)\overline{\widehat U_A(\chi)},
 \qquad
 Y_\chi=\{y\in\mathcal O_{K_\chi}: y\bar y=\beta_\chi\}.
\]
For $y\in Y_\chi$ let $w_\chi(y)\in V=(E/mE)^G$ have entries
$\operatorname{Tr}_{K_\chi/\mathbb Q(\omega)}
 (y\chi(-g))\bmod mE$. In $\mathbb Z[V]$ write $e(v)$ for
the basis element of the additive group $V$, and $[v]P$ for its
coefficient in $P$.

With $\boldsymbol\Delta$ the constant residue
vector, the number of centred normalized signed companions is
\[
 \frac1m\,[-\boldsymbol\Delta]\,
 \prod_{\chi}\left(\sum_{y\in Y_\chi}e(w_\chi(y))\right).
\]
This is a count for a fixed ordered low, with no quotient by adjoints
or group automorphisms. Each $Y_\chi$ has a finite ideal-and-unit
description below, including zero targets. The formula gives a finite
mathematical reduction, not a running-time bound.
\end{theorem}

\begin{proof}
Since $3\nmid m$, every $d\mid\exp(G)$ is prime to three and the orbit
of $\chi$ consists of the $\varphi(d)$ characters $\chi^u$,
$u\in(\mathbb Z/d)^\times$. The corresponding field over
$\mathbb Q(\omega)$ is $K_\chi$ of degree $\varphi(d)$.
The multiplicity of isomorphic fields is retained: choose one field
\emph{per orbit}, not just one per order. Complex conjugation in
$y\bar y$ conjugates both $\omega$ and $\zeta_d$; by contrast
the automorphisms in the orbit traces fix $\omega$.

The physical contrast
$Z=(a-\nobreak c)+\nobreak(b-\nobreak c)\omega=\nobreak(1-\nobreak\omega)U-\nobreak h(1+\nobreak\omega)$ has
nonprincipal Fourier values $(1-\omega)\widehat U$. Thus the pooled lag target
$2(mh+1)\mathbf1_{t=0}-2h$ gives exactly the component norm
conditions; at the principal character both contrast sums equal
$-1$. Conversely the norms on all orbits and these principal values
give all literal lags by Fourier inversion on $G$.

Given a candidate tuple, extend it to the characters of each orbit by
Galois conjugation and put the principal $U$-value equal to $\Delta$.
The inverse Fourier coefficient at $g$ is uniquely
\[
 u_g=\frac1m\left(\Delta+\sum_\chi
 \operatorname{Tr}_{K_\chi/\mathbb Q(\omega)}
 (y_\chi\chi(-g))\right).
\]
Each trace is an Eisenstein integer. Thus $u_g\in E$ at every site
if and only if the displayed numerators vanish modulo $mE$
coordinatewise. This is precisely the coefficient condition in
$\mathbb Z[V]$, counted with multiplicity even when distinct tuples
give equal residues.

Each tuple satisfying the coefficient condition gives a unique signed row. At site $g$
write $u_g=v+w\omega$ and take $(v,w-v,h-w)$. The imposed principal value
gives colour totals $(r,s,s)$. Conversely the Fourier transform of a signed
companion determines its tuple uniquely. Thus the count before division
by $m$ includes all translates, even for rows with negative entries.

For completeness, if $\beta_\chi=0$, then $Y_\chi=\{0\}$.
Otherwise a nonpositive real conjugate excludes solutions. For a
totally positive target the integral ideals $I$ with
$I\bar I=(\beta_\chi)$ form a finite list obtained from its prime
factorization. For each principal $I=(t)$ the ratio
$\beta_\chi/(t\bar t)$ is a totally positive real unit.
Exactly when it belongs to the norms of units of $\mathcal O_{K_\chi}$
does $I$ contribute: choose one norm-corrected generator and
multiply it by every root of unity of $K_\chi$. This is exhaustive
since a norm-one integral unit is a root of unity by Kronecker.
It assumes neither class number one nor unramifiedness at all finite
places, even for $d=2$. A field solver and those unit-group tests
are not supplied by the counting formula.

Finally $3s=mh+1$, so multiplication by $s$ is an automorphism of $G$.
The second-colour moment $M(B)=\sum_g b_g g\in G$ changes by $s t$
under the translate $B(g-t)$. Each translation orbit of a signed high
therefore has size $m$ and exactly one member with $M(B)=0$, including
groups of even order. For nonnegative quotient companions, test
$v\ge0$, $w-v\ge0$, and $h-w\ge0$ after inversion. These are automatic
when $h\ge8(m-1)$: a negative bin would give
$4N(Z)\ge(h+3)^2$ at that site, exceeding four times the
total pooled zero-lag energy $2(m-1)h+2$. No native lift is implied.
\end{proof}

\begin{corollary}[Size of the Fourier gluing group]\label{cor:abelian-glue-index}
Use the finite abelian group and the orbit fields of
Theorem~\ref{thm:abelian-fourier-glue}, now including the principal orbit.
In place of $(E/mE)^G$ one may use its subgroup
\[
 W_G=\Big(\prod_\chi\mathcal O_{K_\chi}\Big)/\mathcal F(E[G])
 \quad\text{(additive quotient)},\qquad
 |W_G|=\frac{m^m}{\prod_\chi|\operatorname{disc}
                      \mathbb Q(\zeta_{\operatorname{ord}\chi})|}.
\]
Its exponent is exactly $m$. Here $\mathcal F$ is joint evaluation
at the chosen characters. Take the class of $y$ supported in its
own component for each factor of the counting formula, and target
the negative class of the principal tuple $(\Delta,0,\ldots,0)$.
\end{corollary}
\begin{proof}
The vector of all inverse Fourier numerators modulo $mE$ embeds $W_G$
in $(E/mE)^G$: its kernel on the product is precisely the integral
group ring by inversion. The same formula gives $m W_G=0$.
The principal idempotent tuple $(1,0,\ldots,0)$ corresponds to the
constant coefficient $1/m$ at every site. Its additive order is
$m$ in $W_G$ because $E\cap\mathbb Q=\mathbb Z$.

Over $\mathbb Z$ the Fourier image of $\mathbb Z[G]$ has finite
index $I$ in $B_0=\prod_\chi\mathbb Z[\zeta_{\operatorname{ord}\chi}]$.
The discriminant of $\mathbb Z[G]$ has absolute value $m^m$:
in the group basis the regular trace of the product of two elements
is $m$ if their product is the identity, zero otherwise.
The discriminant of $B_0$ is the product of the field discriminants
(with repeated orbits retained). The change-of-basis formula gives
$I^2=m^m/\lvert\operatorname{disc}(B_0)\rvert$. Since $3\nmid m$, the rational
character orbits stay intact over $\mathbb Q(\omega)$; moreover
$E\otimes\mathbb Z[\zeta_d]=\mathbb Z[\omega,\zeta_d]
=\mathcal O_{K_\chi}$ by coprimality and the cyclotomic power basis.
Extension from $\mathbb Z$ to the free rank-two lattice $E$ makes
the additive cokernel two copies of the integral cokernel. Hence
$|W_G|=I^2$, the displayed ratio, \emph{not its square}.
\end{proof}

The formula for $I$ is the abelian case of K\"unzer's total index formula~\cite[Proposition~1.1.5]{Kuenzer}. Mahatab and Sampath compute the cyclic Smith factors~\cite[Theorem~2.18]{MS}.

For $C_4$, integer Fourier evaluation into
$\mathbb Z\times\mathbb Z\times\mathbb Z[i]$ at the evaluation
points $1,-1,i$, with both integer coordinates of the last recorded,
has matrix
\[
 \begin{pmatrix}1&1&1&1\\1&-1&1&-1\\1&0&-1&0\\0&1&0&-1\end{pmatrix}.
\]
The gcds of all $k$-rowed minors are $1,1,2,8$ for $k=1,2,3,4$.
Thus the Smith factors are $1,1,2,4$ and
$W_{C_4}\simeq(\mathbb Z/2\oplus\mathbb Z/4)^2$ has $64$ elements,
rather than the $65\,536$ in $(E/4E)^4$. This smaller state group
does not imply a practical running-time bound at general orders.

A four-site example shows why the components must be tested together. For $G=C_4$ and $h=2$, take the low $(2,0,0)$ at zero and $(0,1,1)$
at each other site. It has inventory $(2,3,3)$, and itself is a high:
its nonprincipal $U$-value at both $-1$ and $i$ is $x=2+\omega$,
of norm three. Each complementary target is $2\cdot3-3=3$.
The two fields are $\mathbb Q(\omega)$ and $\mathbb Q(\omega,i)$.
In either, a generator of norm three is $x$ times a root of unity:
modulo $1-\omega$ the rings are respectively $\mathbb F_3$ and
$\mathbb F_9=\mathbb F_3[i]$, so norm zero forces divisibility by
$1-\omega$; its own norm is three. The remaining norm-one unit is a
root of unity. There are six and twelve choices, respectively.

Write the tuple as $(x\eta,x\kappa i^k)$, $\eta\in\mu_6$,
$\kappa\in\mu_3$, $k\in\mathbb Z/4$. The principal value $\Delta=2+5\omega$
is congruent to $x$ modulo $4E$, with $x$ invertible modulo four.
At $j$ of parity opposite $k$ the trace from the order-four field is
zero; division by four thus requires $\eta=(-1)^k$, the six units
being distinct modulo four. At $j=k$ the numerator then reduces to
$2x(1+\kappa)$ modulo four, forcing $\kappa=1$ since the cubic
units are distinct modulo two. Conversely all four tuples are actual
translates of the low. Of the $72$ norm-generator tuples, four
give integral (here nonnegative) highs and one has centred
second-colour moment. A mismatched tuple $(-x,x)$ takes its first
component from the true translate by one and the second from the
original. At zero its inverse numerator is $\Delta-x+2x=4+6\omega$,
not divisible by four in $E$. Thus even two individually realized
nonprincipal components need not arise together in an integral high.
The supplement checks the norm choices and the index in Corollary~\ref{cor:abelian-glue-index} for this example using exact arithmetic.

The supplement's note on right lags in finite groups extends the gluing test to groups that can be nonabelian. At a group element $g$ a right lag compares $g$ and $gs$, while a left lag compares $g$ and $sg$. The note proves the right-lag count using the group ring. For group orders prime to three, the note also asks when right-lag solutions satisfy the left-lag equations. It gives the proof and a worked example on the dihedral group of order eight.

At length 56 the quotient formulas give many compatible histograms. The native search tries their letter arrangements and excludes them all.

\section{Evidence and open questions}\label{sec:evidence}
The census and the three exclusions are computational results. All 155 supplied pairs pass the native lag equations. Their canonical representatives are distinct under the action in Section~\ref{sec:intro}, and their orbit sizes give the ordered counts. Table~\ref{tab:evidence} describes the searches of Sections~\ref{sec:47}--\ref{sec:56} and the parts reproduced by the source supplement.

\begin{table}[tbp]
\caption{Replay scope for the census and exclusions.}
\label{tab:evidence}
\centering\HouseTableSize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.12\linewidth}>{\raggedright\arraybackslash}p{.40\linewidth}>{\raggedright\arraybackslash}p{.39\linewidth}@{}}
\toprule
Lengths & Public checks and replays & Coverage evidence for the full claim\\
\midrule
Through 26, 32 & C++ searches recover each class and its orbit size. & Complete native enumeration for these lengths.\\
29, 35, 38, 41, 44 & Check every representative and orbit size. The length-35 replay also regenerates the seven-column parents. & The searches in Section~\ref{sec:census} account for all rows or lifts.\\
47 & Regenerate all supports, rebuild twelve filled cells and test every orientation of the 794 candidates. & Two joins used one bank. The archive's separate search generated its own rows and found no complementary profiles.\\
50 & Replay all $1{,}641{,}451$ aligned parents modulo four and check all forty survivors. & Recorded native tests use the parent stream reproduced by separate generators. The archive's separate search decides all 904 frames.\\
56 & Rebuild the seven-column atlas. Repeat the modular tests on both exceptional sectors and four generic batches. & Recorded native searches cover the three disjoint sets of Table~\ref{tab:last}. The archive's separate search decides all $39{,}884$ frames.\\
\bottomrule
\end{tabular}
\end{table}

At 47 the first search took 36.04 hours from the start of generation on an RTX~5090 to the end of the second CPU join. The CPU replay enumerates every filling in each selected cell using the outward disk inequalities, without the GPU projection windows.

The archive search classifies the $k=3$ case of the $k$-ary Legendre pairs of~\cite{KLW}. It reproduced all eighteen completed lengths (the seventeen rows of Table~\ref{tab:census} and length 56) by joining complementary profiles at odd primes and lifting column counts at composite lengths. It recovered each representative and its orbit size. The ordered counts are $15{,}588{,}536$ ordered pairs with both sums fixed at $-1$, or $140{,}296{,}824$ with free row phases.

Through length 14 the archive verifier enumerates each domain. At larger lengths it checks the partition, completed search records, pairs and orbit sizes. Coverage also depends on each generator exhausting its inputs. The archive supplies source, work-unit plans and execution records for all eighteen lengths. Its 235 signatures authenticate the audit records. The length-50 complemented-key counter records the size of the candidate domain. The run used unit-invariant buckets and exact lag profiles at width 25. The recorded runs at 47 and 56 also used a second build from the same source, identified by the method and execution records. At 47, two passes of 512 slices took 15 hours 21 minutes 41 seconds across four GPUs. Length 50 took 756 seconds on an RTX~5090. The 100 slices at 56 used 16,105 worker-seconds and finished in 1 hour 45 minutes 41 seconds including the merge.

At length 53 the normalized rows have contents $(17,18,18)$. The prime-length reduction in Section~\ref{sec:47} applies, with a different enumeration of affine supports. Does any pair meet~\eqref{eq:counts} at every nonzero lag?

\section*{Formal verification}
On 2026-12-20, the deposited package built and replayed with Lean 4.36.0, the independent checker nanoda accepted its roots, and the proofs used only Classical.choice, Quot.sound and propext. The proof library has 46 modules and 16 checked roots. Two roots for Lemma~\ref{lem:scalar-time} share a check at length two. The word with exponents $1,2$ has sum $-1$ and is its own mate.

The project at the root of the supplement states eight results separately and proves them from the library. It covers the four clauses of Theorem~\ref{thm:factor-reconstruction}, the inert-prime obstruction in Lemma~\ref{lem:inert-mate} and three parts of Lemma~\ref{lem:scalar-time}. The supplement gives the comparison command.

The census and the unrestricted exclusions at 47, 50 and 56 use exhaustive generation. Lean proves the permutation congruence (Lemma~\ref{lem:permutation-three}) and integral-factor reconstruction (Theorem~\ref{thm:factor-reconstruction}). For Lemma~\ref{lem:scalar-time}, Lean identifies every coefficient of $Y$ with an integer and proves the sum and autocorrelation identities. For a normalized pair it also proves $H=2m-U_AU_A^*$ coefficient by coefficient. The length-eight counterexample and the strict Fourier bound for the 79th length-50 word are separate Lean examples outside the 16 roots.

The supplement checks both orders of each of the 155 representatives. It first compares the two expressions for $H$ at every site. It then forms the integer row $Y$ and checks its sum and autocorrelation. Comparing the autocorrelations alone could miss a change of orientation.

At length 47, Lean proves Lemma~\ref{lem:inert-mate} and rules out any mate for 1,125 distinct listed words. The integer reader matches those words to the catalogue of 1,588. The other individual exclusions in Proposition~\ref{prop:terminal-norms} use 429 quadratic norm calculations and 34 integer-lattice calculations. For the 794 listed pairings, Lean proves that a single character rejects all 36,524 relative orientations (Proposition~\ref{prop:terminal-character}).

At even lengths, Lean proves Lemma~\ref{lem:double-width} and both parts of Corollary~\ref{cor:quotient-lags}. It checks the forty discrepancy gcds in Proposition~\ref{prop:fifty-moduli} and the example's inventories, proper folds, pass modulo two and failure modulo four. Lean checks the listed pairs at 50 and 56 at all four primitive powers of $27+10\omega\bmod31$ and $50+68\omega\bmod73$, respectively. Lean proves the base-character necessity for native pairs. The text proves it from the corresponding exact folds of widths ten and eight. Lean checks one complete antipodal fibre at each length and excludes a ternary mate for each of the 87 words in Proposition~\ref{prop:even-single}.

\section*{Availability}
The Zenodo deposit\ifx\PaperDOI\PaperEmpty\else{} (\href{https://doi.org/\PaperDOI}{doi:\PaperDOI}\ifx\PaperDate\PaperEmpty\else, \PaperDate\fi)\fi{} includes the files listed below. The two tables open directly and allow both row phases to vary.
\begin{center}
\begin{tabular}{ll}
\texttt{cyclic-ternary-census-counts.tsv} & Counts by length\\
\texttt{cyclic-ternary-census-orbits.tsv} & Representatives and orbit sizes\\
\texttt{cyclic-ternary-census-supplement.zip} & Source and sum-normalized census\\
\texttt{cyclic-ternary-census-data.tar.zst} & Search, run records and verifier
\end{tabular}
\end{center}
For the sum-normalized representatives, open \texttt{classes.tsv} in the source supplement. Preserve the leading zeros in both words. The supplement also contains the article's \TeX{} source, the Lean proofs, and the CUDA generator and both joins for the first length-47 search. The data archive contains the corroborating searches, their execution records and the signed code audits. The supplement gives commands to compare the two sets of representatives class by class.

\section*{Use of generative AI}
Generative AI tools assisted with the mathematics, proofs, programs and text. The author is responsible for all content.

\bibliographystyle{amsplain}

\end{document}